\documentclass[11pt]{article}
\usepackage{float}
\usepackage[colorlinks]{pubpaper}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\sgn}{sgn}
\usepackage{needspace}
\usepackage{placeins}
\usepackage{array}
\usepackage{tikz}
\floatstyle{ruled}
\newfloat{algorithm}{htbp}{loa}
\floatname{algorithm}{Algorithm}
\floatstyle{plain}
\usepackage[noend]{algpseudocode}
\usetikzlibrary{arrows.meta}
\newcommand{\AT}{\operatorname{AT}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{The Alon--Tarsi constants of orders 11 to 16}
\author{Nils Juenemann\\ {\small\href{mailto:arxiv@nilsjuenemann.de}{\texttt{arxiv@nilsjuenemann.de}}}}
\date{November 30, 2026}
\hypersetup{pdftitle={The Alon--Tarsi constants of orders 11 to 16},pdfauthor={Nils Juenemann}}

\begin{document}
\maketitle

\begin{abstract}
The Alon--Tarsi constant $\AT(n)$ is the difference between the numbers of even and odd Latin squares of order $n$
whose diagonal entries all equal a prescribed symbol, divided by $(n-1)!$. I compute $\AT(n)$ for $11 \le n \le 16$,
extending the previously known range $n \le 10$; $\AT(16)$ has $77$ decimal digits. For $n = 12, 14, 16$ the values
give the difference between the numbers of even and odd Latin squares of order $n$, the quantity in the Alon--Tarsi
conjecture, and, through a theorem of Aharoni and Loebl, the same difference for reduced Latin squares of orders $13$,
$15$ and $17$. A Schur complement and the dual Cauchy identity express $\AT(n)$ as a weighted sum, over partitions, of
traces of compositions of four linear maps between permutation-fixed subspaces of Schur modules. For even $n$, a second
formula in the same traces restricts the sum to partitions with at most $n-1$ columns, making the computation of
$\AT(16)$ feasible. The traces are computed modulo primes, and the values are reconstructed uniquely by the Chinese
remainder theorem, using a $p$-adic divisibility theorem and explicit a priori bounds proved in the paper. For
$n = 15$ the reconstruction also uses a congruence of Berndsen.
\end{abstract}

\section{Introduction}\label{sec:1}

The \emph{sign} of a Latin square of order $n$ is the product of the signs of its $n$ rows and its $n$ columns, each read
as a permutation. A Latin square is \emph{even} if its sign is $+1$ and \emph{odd} otherwise, and $L_n^e$ and $L_n^o$
are the numbers of even and odd Latin squares of order $n$. Alon and Tarsi \cite{AT} conjectured that $L_n^e \ne L_n^o$
for every even $n$; the survey of Friedman and McGuinness \cite{FM} describes its many equivalent forms and
consequences. For odd $n \ge 3$ the two numbers are always equal, and Zappa \cite{Zappa} extended the conjecture to all $n$. A
Latin square is \emph{unipotent} if all entries on its main diagonal are equal. Following Zappa \cite{Zappa} and Drisko
\cite[(1)]{Drisko98}, the \emph{Alon--Tarsi constant} is
\[
  \AT(n) = \frac{\mathrm{fdels}(n) - \mathrm{fdols}(n)}{(n-1)!},
\]
where $\mathrm{fdels}(n)$ and $\mathrm{fdols}(n)$ count the even and odd unipotent Latin squares of order $n$ whose
diagonal symbol is one fixed symbol. For even $n$ one has $L_n^e - L_n^o = n!\,(n-1)!\,\AT(n)$
\cite[(2)]{Drisko98}, so the Alon--Tarsi conjecture says $\AT(n) \ne 0$ for even $n$, and Zappa's extended conjecture
says $\AT(n) \ne 0$ for all $n$.

The conjecture is known for $n = p+1$ (Drisko \cite{Drisko97}) and $n = p-1$ (Glynn \cite{Glynn}) with $p$ an odd prime,
and the extended conjecture for $n = p$ (Drisko \cite{Drisko98}). Drisko also derived further orders from Zappa's
argument that passes from $n$ to $2n$, but Glynn \cite{Glynn} found a gap in that argument (see also
\cite[p.~7]{SW12}). In each case the proof determines the number modulo a power of $p$, which is enough to show that it
is nonzero, but says little about its actual size. Exact values are known only for small $n$. Janssen's counts of
reduced Latin squares \cite[Table~I]{Janssen} give $\AT(n)$ for $n = 2, 4, 6, 8$, and Zappa lists the values for
$n \le 8$, from Marini and Pirillo \cite[Section~5.2]{Zappa} (see also \cite[p.~7]{SW12}). Stones and Wanless gave
$\AT(9)$ as the difference between the numbers of row-even and row-odd reduced Latin squares of order $9$
\cite[p.~7 and Table~3]{SW12}. Berndsen \cite[Table~2.2]{Berndsen} computed $\AT(9)$ and $\AT(10)$ in 2012, by a
signed version of the recursion of McKay and Rogoyski for the number of Latin squares \cite[Sections~2.6.2
and~2.7]{Berndsen}. The sequence is \href{https://oeis.org/A065711}{A065711} in the OEIS \cite{OEIS}, and there it ends at $n = 10$.

The conjecture also has algebraic forms. Zappa \cite{Zappa} expressed it through the Cayley determinant of the
determinant tensor, Huang and Rota \cite{HR} related it to straightening coefficients, and Kumar and Landsberg
\cite{KL} showed that for even $n$ it is equivalent to the non-vanishing of an integral over $\mathrm{SU}(n)$ and to a
special case of a conjecture of Hadamard and Howe on plethysms. These forms have been used to prove equivalences; I am
not aware of their use for computing $\AT(n)$. The method of this paper is such a use: it evaluates the relevant
coefficient through Schur functors, on spaces whose dimensions are plethysm coefficients (Remark~\ref{rem:plethysm}).

The aim of this paper is to extend the sequence by six terms.

\begin{theorem}\label{thm:1.1}
For $11 \le n \le 16$ the Alon--Tarsi constant $\AT(n)$ has the value given in Table~\ref{tab:all}.
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{rrl}
\toprule
$n$ & $\AT(n)$ & source \\
\midrule
$2$ & $1$ & \cite{Janssen, Zappa} \\
$3$ & $-1$ & \cite{Zappa} \\
$4$ & $4$ & \cite{Janssen, Zappa} \\
$5$ & $-24$ & \cite{Zappa} \\
$6$ & $2304$ & \cite{Janssen, Zappa} \\
$7$ & $368640$ & \cite{Zappa} \\
$8$ & $6210846720$ & \cite{Janssen, Zappa} \\
$9$ & $2086844497920$ & \cite{SW12, Berndsen} \\
$10$ & $27369126116720640000$ & \cite{Berndsen} \\
$11$ & $9904985329671708711321600$ & this paper \\
$12$ & $10643344143791234193695528976384000$ & this paper \\
$13$ & $-73133376277649894424387922335746752512000$ & this paper \\
$14$ & $24040533935192477180932610082418587721375363891200000$ & this paper \\
$15$ & $-3995849544144290115745505286477796810240248915853049856000000$ & this paper \\
$16$ & $10226392768122068896613190789663904510054769039698648521737239787470848000000$ & this paper \\
\bottomrule
\end{tabular}
\caption{The Alon--Tarsi constants $\AT(n)$ for $2 \le n \le 16$. The values for $n \le 10$ are those of the OEIS
sequence \href{https://oeis.org/A065711}{A065711} \cite{OEIS}, with the sources discussed above; the values for
$11 \le n \le 16$ are Theorem~\ref{thm:1.1}. Prime factorisations are in Table~\ref{tab:fact}.}
\label{tab:all}
\end{table}

The proof of the theorem is an exact computer calculation. That these six numbers are nonzero was known before: for
$n = 11, 12, 13, 14$ by Drisko's theorems with $p = 11$ and $p = 13$, for $n = 16$ by Glynn's theorem with $p = 17$, and
for $n = 15$ from Berndsen's congruence for $\AT(p+2)$ with $p = 13$ (Section~\ref{sec:checks}). The new results are
the exact values. For even $n$ they give the differences $L_n^e - L_n^o = n!\,(n-1)!\,\AT(n)$ for $n = 12, 14, 16$,
and with a theorem of Aharoni and Loebl the differences between the numbers of even and odd reduced Latin squares of
orders $13$, $15$ and $17$ (Corollary~\ref{cor:reduced}).

The method computes the coefficient of a monomial in a power of the determinant. Write
\[
  c_r(M) = [x^M] \det(X)^r
\]
for the coefficient of the monomial $\prod_{i,j} x_{ij}^{M_{ij}}$ in the $r$-th power of the determinant of a $k \times
k$ matrix $X$ of indeterminates, where $M$ is a $k \times k$ matrix of nonnegative integers. Up to sign and a factorial,
$\AT(n)$ is $c_{n-1}(J_n - I_n)$, and for even $n$ also $c_n(J_n)$ (Lemma~\ref{lem:at}). The key idea is to split $X$
into four blocks. The Schur complement turns $\det(X)^r$, up to powers of the determinants of the two diagonal blocks, into a power
of $\det(I - Y)$ for a product $Y$ of the four blocks and two inverses, and the dual Cauchy identity expands this power over partitions $\nu$. Each term is the trace
of a product of four linear maps, one for each block, acting on Schur modules. Since every variable of the two off-diagonal blocks has
exponent $1$, only the parts of these maps on small subspaces fixed by permutations survive. The computation therefore
splits into independent pieces, one for each partition, and these pieces are small enough to be computed modulo primes
with dense linear algebra. For even $n$ the two descriptions of $\AT(n)$ lead to two formulas in the same traces. The
second one needs only the partitions with at most $n-1$ columns, which made $n = 16$ feasible.

Section~\ref{sec:2} recalls how $\AT(n)$ is a coefficient of a power of the determinant and proves the divisibility
and the bounds used for the Chinese remainder theorem. Section~\ref{sec:block} proves the block trace formula and its two even forms.
Section~\ref{sec:comp} describes the evaluation of the traces and the runs. Section~\ref{sec:checks} lists the checks
against the literature, gives the consequences for reduced squares and remarks on the arithmetic of the values.
Section~\ref{sec:conclusion} discusses the signs of the block traces and open questions.
Appendix~\ref{sec:algo} states the formulas that the reference kernel of the program evaluates.

Throughout, $J_k$ is the $k \times k$ all-ones matrix, $I_k$ the identity matrix, and $P_\pi$ the matrix of a
permutation $\pi$, with entries $1$ in the cells $(i, \pi(i))$.

\section{Coefficients of determinant powers}\label{sec:2}

\subsection{Latin squares as coefficients}

Expanding each of the $r$ factors of $\det(X)^r$ into permutations gives
\begin{equation}\label{eq:2.1}
  c_r(M) = \sum_{(\tau_1, \dots, \tau_r)} \sgn\tau_1 \cdots \sgn\tau_r ,
\end{equation}
the sum over the ordered $r$-tuples of permutations with $P_{\tau_1} + \dots + P_{\tau_r} = M$. An ordered
decomposition $(P_1, \dots, P_n)$ of $J_n$ into permutation matrices is the same thing as a Latin square of order $n$
with symbol $s$ in the cells of $P_s$. Then $P_s$ is the matrix of the \emph{symbol permutation} of $s$, which maps
each row to the column where $s$ occurs. Janssen's identity \cite[Theorem~3.2]{Janssen} (see also
\cite[Proposition~2]{Wanless04}) says that the product of the signs of the rows, the columns and the symbol
permutations of a Latin square of order $n$ is $(-1)^{\binom n2}$ (Janssen writes $(-1)^{\lfloor n/2 \rfloor}$, which
is the same sign). Hence the sign of a Latin square in the sense of Section~\ref{sec:1} is $(-1)^{\binom n2}$ times the
product of the signs of its symbol permutations.

\begin{lemma}\label{lem:at}
\begin{enumerate}[label=(\arabic*)]
\item $c_{n-1}(J_n - I_n) = (-1)^{\binom n2}\,(n-1)!\,\AT(n)$ for every $n \ge 2$.
\item $c_n(J_n) = (-1)^{\binom n2}\,n!\,(n-1)!\,\AT(n)$ for every even $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \eqref{eq:2.1}, $c_{n-1}(J_n - I_n)$ is the sum over the ordered decompositions $(P_2, \dots, P_n)$ of $J_n - I_n$
of the product of their signs. Adding $P_1 = I_n$, whose sign is $+1$, these are the Latin squares with all diagonal
entries equal to $1$, counted with the product of the signs of their symbol permutations. By Janssen's identity this
is $(-1)^{\binom n2}(\mathrm{fdels}(n) - \mathrm{fdols}(n))$, where the fixed diagonal symbol is $1$.

(2) Let $(P_1, \dots, P_n)$ be a decomposition of $J_n$ and $P_1 = P_\pi$. Multiplying every $P_s$ on the right by
$P_\pi^{-1}$ gives a decomposition with first matrix $I_n$ and changes the product of the signs by $(\sgn\pi)^n = 1$.
For each of the $n!$ permutations $\pi$ this is a bijection between the decompositions with $P_1 = P_\pi$ and those with
$P_1 = I_n$, and the latter give $c_{n-1}(J_n - I_n)$. Part (1) completes the proof.
\end{proof}

Part (2) is Zappa's reduction to unipotent squares. For odd $n \ge 3$ the number $c_n(J_n)$ vanishes: swapping two
columns maps the decompositions of $J_n$ bijectively to themselves and multiplies each term of \eqref{eq:2.1} by
$(-1)^n = -1$. Odd orders therefore have to be computed through part (1).

\subsection{Divisibility}

The values are recovered from their residues modulo several primes. A known divisor of $\AT(n)$ reduces the number of
primes that are needed, and for $n = 15, 16$ it is needed. The divisor comes from a recursion that removes one row and
one column of $M$ and whose weights are explicit integers.

\begin{lemma}\label{lem:rec}
Let $k \ge 2$, $r \ge 1$, and let $M$ be a $k \times k$ matrix of nonnegative integers with all row and column sums
equal to $r$. Choose a cell $(u, v)$, put $e = r - M_{uv}$, let $B$ be the $(k-1) \times (k-1)$ matrix obtained from $M$
by deleting row $u$ and column $v$, let $\alpha$ be row $u$ of $M$ without the entry in column $v$, and let $\beta$ be
column $v$ of $M$ without the entry in row $u$. Then
\[
  c_r(M) = (-1)^{r(u+v) + e} \sum_{T} \Bigl(\prod_{i,j} \binom{B_{ij} + T_{ij}}{T_{ij}}\Bigr)\, c_r(B + T),
\]
where $T$ runs over the $(k-1) \times (k-1)$ matrices of nonnegative integers with row sums $\beta$ and column sums
$\alpha$. Every $B + T$ has all row and column sums equal to $r$. For $k = 1$ one has $c_r((r)) = 1$.
\end{lemma}

\begin{proof}
Moving row $u$ and column $v$ to the front by cyclic shifts multiplies the determinant by $(-1)^{u+v}$, so $\det(X)^r$ is
multiplied by $(-1)^{r(u+v)}$, and it suffices to treat the cell $(1,1)$. Write
\[
  X = \begin{pmatrix} z & a^{\mathsf T} \\ b & Y \end{pmatrix}
\]
with a scalar $z = x_{11}$, column vectors $a$ and $b$ of length $k-1$, and a $(k-1) \times (k-1)$ block $Y$. Expanding
along the first row and the first column gives $\det X = z \det Y - a^{\mathsf T} \operatorname{adj}(Y)\, b$. Let
$\mathcal L = \sum_{i,j} b_i a_j\, \partial/\partial y_{ij}$. Since $\det(Y + t\, b a^{\mathsf T}) = \det Y + t\,
a^{\mathsf T}\operatorname{adj}(Y)\, b$ is linear in $t$, one has $\mathcal L \det Y = a^{\mathsf T}
\operatorname{adj}(Y)\, b$ and $\mathcal L^2 \det Y = 0$. Hence $\mathcal L^e (\det Y)^r = r(r-1)\cdots(r-e+1)\,(\det
Y)^{r-e} (a^{\mathsf T}\operatorname{adj}(Y)\, b)^e$, and the binomial theorem gives
\[
  [z^{r-e}] \det(X)^r = \binom re (-1)^e (\det Y)^{r-e} (a^{\mathsf T}\operatorname{adj}(Y)\, b)^e
  = (-1)^e \frac{\mathcal L^e}{e!} (\det Y)^r .
\]
The operators $b_i a_j\,\partial/\partial y_{ij}$ commute, so $\mathcal L^e/e! = \sum_T \prod_{i,j} (b_i
a_j)^{T_{ij}} \partial^{T_{ij}}/\partial y_{ij}^{T_{ij}} / T_{ij}!$, the sum over the matrices $T$ of nonnegative integers
with entry sum $e$. Applied to a monomial $y^C$, the term of $T$ gives $\prod_{i,j} \binom{C_{ij}}{T_{ij}}\, a^{\alpha'}
b^{\beta'} y^{C - T}$, where $\beta'$ and $\alpha'$ are the row and column sums of $T$. The coefficient of $z^{M_{11}}
a^\alpha b^\beta y^B$ therefore collects exactly the matrices $T$ with row sums $\beta$ and column sums $\alpha$, with
$C = B + T$ and the weight $\prod \binom{B_{ij} + T_{ij}}{T_{ij}}$. The row sums of $B + T$ are $(r - \beta_i) + \beta_i
= r$, and the column sums are $r$ in the same way. For $k = 1$, $\det(X)^r = x_{11}^r$.
\end{proof}

Write $M! = \prod_{i,j} M_{ij}!$ and $v_p(x)$ for the exponent of the largest power of a prime $p$ that divides an
integer $x$, with $v_p(0) = +\infty$. For
$r \ge 0$ and $k \ge 1$ let $\mu_p(r, k)$ be the least value of $v_p(x_1!\cdots x_k!)$ over all nonnegative integers
$x_1, \dots, x_k$ with sum $r$. This minimum has a closed form.

\begin{lemma}\label{lem:factmin}
$\mu_p(r,k) = \sum_{h \ge 1} \max\bigl(\lfloor (r+k-1)/p^h \rfloor - k + 1,\, 0\bigr)$.
\end{lemma}

\begin{proof}
Lowering a positive argument by one does not increase $v_p(x!)$, so $\mu_p(r,k)$ is nondecreasing in $r$. Write
$x_j = p q_j + s_j$ with $0 \le s_j < p$ and put $Q = q_1 + \dots + q_k$. By Legendre's formula $v_p(x!) =
\lfloor x/p \rfloor + v_p(\lfloor x/p \rfloor!)$, so $\sum_j v_p(x_j!) = Q + \sum_j v_p(q_j!) \ge Q + \mu_p(Q, k)$.
Since $s_1 + \dots + s_k \le k(p-1)$, one has $Q \ge Q_0 = \max(0, \lceil (r - k(p-1))/p \rceil)$, and conversely
every $Q$ with $Q_0 \le Q \le \lfloor r/p \rfloor$ and every distribution of $Q$ to the $q_j$ occur for suitable $s_j$.
As $Q + \mu_p(Q,k)$ increases with $Q$, the minimum is $\mu_p(r,k) = Q_0 + \mu_p(Q_0, k)$. Here
$Q_0 = \max(0, \lfloor (r+k-1)/p \rfloor - k + 1)$, so $Q_0 + k - 1 = \lfloor (r+k-1)/p \rfloor$ whenever $Q_0 > 0$.
Iterating with $\lfloor \lfloor y/p^h \rfloor/p \rfloor = \lfloor y/p^{h+1} \rfloor$ and $\mu_p(0,k) = 0$ gives the
formula.
\end{proof}

\begin{theorem}\label{thm:transport}
Let $M$ be a $k \times k$ matrix of nonnegative integers with all row and column sums equal to $r$, and $p$ a prime.
Then $p^e$ divides $M!\,c_r(M)$ for $e = \sum_{j=1}^{k} \mu_p(r, j)$.
\end{theorem}

\begin{proof}
The case $r = 0$ is immediate: then $M = 0$, $c_0(M) = 1$ and $e = 0$. Assume $r \ge 1$, and for $k \ge 2$ multiply
the identity of Lemma~\ref{lem:rec} by $M! = M_{uv}!\,\prod_j \alpha_j!\,\prod_i \beta_i!\,B!$. Since
$\prod_{i,j}\binom{B_{ij}+T_{ij}}{T_{ij}} = (B+T)!/(B!\,T!)$ and row $i$ of $T$ has sum $\beta_i$,
\[
  M!\,c_r(M) = \pm \sum_T M_{uv}!\,\prod_j \alpha_j! \,\prod_i \binom{\beta_i}{T_{i1}, \dots, T_{i,k-1}}\,
  (B+T)!\,c_r(B+T)
\]
with multinomial coefficients. The $k$ numbers $M_{uv}, \alpha_1, \dots, \alpha_{k-1}$ form row $u$ of $M$ and have sum
$r$, so $p^{\mu_p(r,k)}$ divides $M_{uv}!\,\prod_j \alpha_j!$. Every $B + T$ is a $(k-1) \times (k-1)$ matrix with all
row and column sums $r$, so induction on $k$ finishes the proof. For $k = 1$, $M!\,c_r(M) = r!$ and $v_p(r!) =
\mu_p(r,1)$.
\end{proof}

\begin{corollary}\label{cor:divisor}
$2^{47}\, 3^{12}\, 5^3\, 7$ divides $\AT(15)$, and $d_{16} = 2^{53}\, 3^{10}\, 5 \cdot 7 \cdot 11 \cdot 13$ divides
$\AT(16)$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:transport} to $M = J_{15} - I_{15}$ with $r = 14$ and to $M = J_{16}$ with $r = 16$; in both
cases $M! = 1$. With Lemma~\ref{lem:at}, $v_p(\AT(15)) \ge \sum_{j=1}^{15} \mu_p(14,j) - v_p(14!)$ and
$v_p(\AT(16)) \ge \sum_{j=1}^{16} \mu_p(16,j) - v_p(16!) - v_p(15!)$. Lemma~\ref{lem:factmin} gives the exponents
$47, 12, 3, 1$ for $p = 2, 3, 5, 7$ and $n = 15$, and $53, 10$ for $p = 2, 3$ and $n = 16$. Stones and Wanless
\cite[Theorems~3.6 and~3.8]{SW12} showed that for even $n$ every $t$ with $2 \le t \le n-1$ divides $\AT(n)$, except $t = n-1$
when $n-1$ is prime (Table~\ref{tab:lit}); for $n = 16$ this gives the factors $5, 7, 11, 13$.
\end{proof}

The true exponents are much larger (Table~\ref{tab:fact}): for example $v_2(\AT(16)) = 94$.

\subsection{Bounds}

An a priori bound for the absolute value is also needed. Br\`egman's theorem gives one.

\begin{lemma}\label{lem:bound}
Let $M$ be a $k \times k$ $(0,1)$-matrix with all row and column sums equal to $r$. Then
$|c_r(M)| \le \prod_{t=1}^{r} (t!)^{k/t}$. In particular
\[
  |\AT(n)| \le \frac{\prod_{t=1}^{n} (t!)^{n/t}}{n!\,(n-1)!} \ \text{for even $n$}, \qquad
  |\AT(n)| \le \frac{\prod_{t=1}^{n-1} (t!)^{n/t}}{(n-1)!} \ \text{for odd $n$}.
\]
\end{lemma}

\begin{proof}
By \eqref{eq:2.1}, $|c_r(M)|$ is at most the number of ordered decompositions of $M$ into $r$ permutation matrices.
Choose $P_{\tau_1}, P_{\tau_2}, \dots$ in turn. After $r - t$ choices the remaining matrix is a $(0,1)$-matrix with all
row and column sums $t$, and the number of choices for the next permutation matrix is its permanent. By Br\`egman's
theorem (see \cite[Section~3]{Stones10}) the permanent of a $(0,1)$-matrix with row sums $t$ is at most $(t!)^{k/t}$.
The two bounds for $\AT(n)$ follow with Lemma~\ref{lem:at}, applied to $c_n(J_n)$ for even $n$ and to $c_{n-1}(J_n -
I_n)$ for odd $n$.
\end{proof}

For $n = 15, 16$ a smaller bound comes from splitting the rows into two parts; for $n = 16$ it is smaller by $22$
bits, for $n = 15$ by $6$ bits. Its proof uses the \emph{Fischer pairing} $\langle p, q\rangle = \sum_\alpha \alpha!\,
p_\alpha\, q_\alpha$ of polynomials $p = \sum_\alpha p_\alpha w^\alpha$ and $q$ in the entries of an $s \times s$ matrix
$W$, where $\alpha! = \prod_{i,j} \alpha_{ij}!$. It is bilinear, $\langle p, q\rangle = (p(\partial) q)(0)$, where
$p(\partial)$ replaces each $w_{ij}$ by $\partial/\partial w_{ij}$, and by the chain rule $\langle p \circ L, q\rangle =
\langle p, q \circ L^{\mathsf T}\rangle$ for every linear substitution $L$ of the variables, also between two sets of
variables of different size, and with coefficients in any polynomial ring over $\mathbb C$. For the left multiplication $W
\mapsto gW$ the transpose is $W \mapsto g^{\mathsf T} W$.

\begin{lemma}\label{lem:half}
Let $M$ be a $k \times k$ $(0,1)$-matrix with all row sums equal to $r$, and let $k = k_1 + k_2$ with
$k_1, k_2 \ge 1$. Then
\[
  c_r(M)^2 \le \beta(k_1, r)\, \beta(k_2, r), \qquad \beta(s, r) = \prod_{i=1}^{s} \frac{(r+i-1)!}{(i-1)!} .
\]
In particular $|c_n(J_n)| \le \beta(n/2, n)$ for even $n$.
\end{lemma}

\begin{proof}
The case $r = 0$ is immediate, since then $M = 0$ and $c_0(M) = 1 = \beta(k_1, 0)\,\beta(k_2, 0)$; assume $r \ge 1$.

\emph{Splitting the rows.} Let $M_1$ and $M_2$ be the upper $k_1$ and the lower $k_2$ rows of $M$, and let $X$ be the
generic $k \times k$ matrix with upper rows $Y$ and lower rows $Z$. Then $c_r(M)$ is the coefficient of $y^{M_1}
z^{M_2}$ in $\det(X)^r$. Write $X = AB$ with the $k \times 2k$ matrix $A = \operatorname{diag}(Y, Z)$ and the $2k
\times k$ matrix $B$ consisting of two identity matrices on top of each other. By the Cauchy--Binet formula, $\det X$
is the sum of $\det(A_S)\det(B_S)$ over the $k$-subsets $S$ of the columns of $A$. Here $\det(A_S) \ne 0$ only if $S$
consists of $k_1$ columns $K$ of $Y$ and $k_2$ columns $L$ of $Z$, and then $\det(A_S) = \Delta_K(Y)\,\Delta_L(Z)$,
where $\Delta_K$ is the maximal minor in the columns $K$; and $\det(B_S) = 0$ unless $L$ is the complement $\bar K$,
in which case $\det(B_S) = \pm 1$. So $\det X = \sum_K \varepsilon(K)\,\Delta_K(Y)\,\Delta_{\bar K}(Z)$ with $|\varepsilon(K)|
= 1$; the signs are not needed. Multiplying $r$ such expansions and taking coefficients gives
\[
  c_r(M) = \sum_{\mathcal K} \varepsilon(\mathcal K)\, A_1(\mathcal K)\, A_2(\bar{\mathcal K}), \qquad
  A_1(\mathcal K) = \bigl[y^{M_1}\bigr] \prod_{t=1}^{r} \Delta_{K_t}(Y),
\]
the sum over the sequences $\mathcal K = (K_1, \dots, K_r)$ of $k_1$-subsets of the columns, with $\bar{\mathcal K} =
(\bar K_1, \dots, \bar K_r)$, $|\varepsilon(\mathcal K)| = 1$, and $A_2$ defined like $A_1$ with $Z$ and $M_2$. Since
$\mathcal K \mapsto \bar{\mathcal K}$ is a bijection onto the sequences of $k_2$-subsets, the Cauchy--Schwarz inequality
gives $c_r(M)^2 \le Q_1 Q_2$ with $Q_i = \sum A_i^2$, the sum over all sequences. It remains to show $Q_1 \le \beta(k_1,
r)$; the same argument gives $Q_2 \le \beta(k_2, r)$.

\emph{$Q_1$ as a Fischer pairing.} Let $Y'$ be a second generic $k_1 \times k$ matrix. By the Cauchy--Binet formula,
$\det(Y Y'^{\mathsf T}) = \sum_K \Delta_K(Y)\,\Delta_K(Y')$, so $Q_1$ is the coefficient of $y^{M_1} y'^{M_1}$ in
$\det(Y Y'^{\mathsf T})^r$. For fixed $Y$, $\det(Y Y'^{\mathsf T})^r = \det^r \circ L_Y$ for the linear map $L_Y$ with
$w_{ij} \mapsto \sum_c y_{ic}\, y'_{jc}$. Since $M_1$ has entries $0, 1$, the coefficient of $y'^{M_1}$ in a polynomial
$q$ in $Y'$ is $\langle y'^{M_1}, q\rangle$, and the transpose rule gives
\[
  \bigl[y'^{M_1}\bigr] \det(Y Y'^{\mathsf T})^r = \langle \Phi_Y, \det^r \rangle, \qquad
  \Phi_Y(W) = \prod_{(j,c):\, (M_1)_{jc} = 1}\ \sum_{i} y_{ic}\, w_{ij} .
\]
So $Q_1$ is the coefficient of $y^{M_1}$ in the polynomial $\Pi(Y) = \langle \Phi_Y, \det^r \rangle$. Let $m$ exceed the
degree of $\Pi$ and let $\omega$ be a primitive $m$-th root of unity. For $a \in (\mathbb Z/m)^{k_1 \times k}$ let
$z_a$ have the entries $\omega^{a_{ic}}$ where $(M_1)_{ic} = 1$ and $0$ elsewhere. Averaging $\omega^{-\sum_{i,c} (M_1)_{ic}\, a_{ic}}
\Pi(z_a)$ over $a$ extracts the coefficient of $y^{M_1}$, because $M_1$ has entries $0, 1$. Hence $|Q_1| \le
\max_a |\langle \Phi_{z_a}, \det^r\rangle|$.

\emph{A bound on $\mathrm{SU}(k_1)$.} Fix $z = z_a$ and put $f = \Phi_z$, a homogeneous polynomial of degree $k_1 r$ in
$W$. For $U \in \mathrm{SU}(k_1)$ and the columns $z_c$ of $z$, $f(U) = \prod_{(j,c)} (U^{\mathsf T} z_c)_j$, the
product over the $k_1 r$ pairs with $(M_1)_{jc} = 1$, and $\sum_{(j,c)} |(U^{\mathsf T} z_c)_j|^2 \le \sum_c
\|z_c\|^2 = k_1 r$. By the inequality of arithmetic and geometric means, $|f(U)| \le 1$.

\emph{Averaging.} Let $\bar f(W) = \int_{\mathrm{SU}(k_1)} f(g^{-1} W)\,dg$ with the Haar probability measure. For $g \in
\mathrm{SU}(k_1)$ the transpose rule and $\det(g) = 1$ give $\langle f(g^{-1} \cdot), \det^r\rangle = \langle f,
\det^r\rangle$, so $\langle \bar f, \det^r\rangle = \langle f, \det^r\rangle$, and $|\bar f(I)| \le 1$. The polynomial $\bar f$ is
invariant under left multiplication by $\mathrm{SU}(k_1)$. It is also invariant under the transvections $I + tE_{ij}$,
$i \ne j$, $t \in \mathbb C$: differentiating $\bar f(R(\theta) W) = \bar f(W)$ at $\theta = 0$ for the rotations $R(\theta)$ in
the coordinate plane $(i, j)$, with real and with imaginary off-diagonal entries, shows that $D_{ij} = \sum_l w_{jl}\,
\partial/\partial w_{il}$ annihilates $\bar f$, and $\frac{d}{dt} \bar f((I + tE_{ij}) W) = (D_{ij} \bar f)((I + tE_{ij}) W) = 0$. The
transvections generate $\mathrm{SL}_{k_1}(\mathbb C)$, and an invertible $W$ is $h \cdot \operatorname{diag}(\det W, 1,
\dots, 1)$ with $h \in \mathrm{SL}_{k_1}(\mathbb C)$. Therefore $\bar f(W) = \varphi(\det W)$ for the polynomial $\varphi(d) =
\bar f(\operatorname{diag}(d, 1, \dots, 1))$, and homogeneity of degree $k_1 r$ gives $\varphi(d) = \varphi(1)\, d^r$. Hence
$\bar f = \bar f(I) \det^r$ and
\[
  |\langle f, \det^r\rangle| = |\bar f(I)|\, \langle \det^r, \det^r\rangle \le \langle \det^r, \det^r\rangle .
\]

\emph{Cayley's identity.} Finally $\langle \det^r, \det^r \rangle = (\det(\partial)^r \det(W)^r)(0)$, and Cayley's
identity $\det(\partial) \det(W)^s = s(s+1)\cdots(s+k_1-1) \det(W)^{s-1}$ \cite{CSS} gives $\prod_{s=1}^{r}
\prod_{i=1}^{k_1} (s+i-1) = \beta(k_1, r)$. (Cayley's identity also follows from the invariance argument above:
$\det(\partial)\det^s$ is invariant under left multiplication by $\mathrm{SL}_{k_1}(\mathbb C)$ and homogeneous of
degree $k_1(s-1)$, hence a multiple of $\det^{s-1}$, and one coefficient determines the factor.) For $M = J_n$ with $n$
even take $k_1 = k_2 = n/2$.
\end{proof}

With Lemma~\ref{lem:at} the lemma gives $|\AT(n)| \le \beta(n/2, n) / (n!\,(n-1)!)$ for even $n$ and $|\AT(n)| \le
\sqrt{\beta(\frac{n-1}2, n-1)\, \beta(\frac{n+1}2, n-1)} \big/ (n-1)!$ for odd $n$, applied to $J_n - I_n$. For
$n = 16$ this is $2^{351.4}$, compared with $2^{373.4}$ from Lemma~\ref{lem:bound}, and for $n = 15$ it is $2^{305.2}$,
compared with $2^{311.2}$.

\section{The block trace formula}\label{sec:block}

\subsection{Schur modules}

For a partition $\nu$ with at most $k$ parts let $S_\nu(\Q^k)$ be the irreducible polynomial representation of
$\mathrm{GL}_k(\Q)$ with highest weight $\nu$. It is the value at $\Q^k$ of the Schur functor $S_\nu$, so every $k'
\times k$ matrix $g$ gives a linear map $S_\nu(g) \colon S_\nu(\Q^k) \to S_\nu(\Q^{k'})$ whose matrix entries, in
fixed bases, are polynomials in the entries of $g$, homogeneous of degree $|\nu|$, with $S_\nu(gh) = S_\nu(g)
S_\nu(h)$ \cite[Chapter~I, Appendix~A]{Macdonald}. If $\nu$ has more than $k$ parts, then $S_\nu(\Q^k) = 0$. For a
square matrix $g$ the trace $s_\nu(g) = \Tr S_\nu(g)$ is the Schur polynomial in the eigenvalues of $g$; in particular
$\dim S_\nu(\Q^m) = s_\nu(1^m)$, the Schur polynomial at $m$ variables equal to $1$. It is nonzero exactly when $\nu$
has at most $m$ parts. Write $\nu'$ for the conjugate partition.

Replacing $x$ by $-x$ in the dual Cauchy identity \cite[Chapter~I, (4.3$'$)]{Macdonald} gives $\prod_{i,j}(1 - x_i
y_j) = \sum_\nu (-1)^{|\nu|} s_\nu(x)\, s_{\nu'}(y)$. With $y = (1^m)$ and $x$ the eigenvalues of a square matrix $Y$
this reads
\begin{equation}\label{eq:cauchy}
  \det(I - Y)^m = \sum_{\nu} (-1)^{|\nu|}\, s_{\nu'}(1^m)\, s_\nu(Y),
\end{equation}
where the sum is finite: $s_\nu(Y) = 0$ when $\nu$ has more parts than $Y$ has rows, and $s_{\nu'}(1^m) = 0$ when
$\nu_1 > m$.

The inverse of a matrix enters through the Schur complement, and the following duality makes the resulting terms
polynomial. Let $k \ge \nu_1$ and let $\kappa = (k - \nu_a, \dots, k - \nu_1)$ be the complement of $\nu$ in the $a
\times k$ rectangle, where $\nu$ is padded with zeros to $a$ parts. The dual of $S_\nu(\Q^a)$, twisted by the $k$-th
power of the determinant, is isomorphic to $S_\kappa(\Q^a)$ \cite[Section~15.5]{FH}. Equivalently there is a
nondegenerate bilinear pairing $\langle\cdot,\cdot\rangle \colon S_\nu(\Q^a) \times S_\kappa(\Q^a) \to \Q$ with
\begin{equation}\label{eq:pairing}
  \langle S_\nu(g) u, S_\kappa(g) w \rangle = \det(g)^k \langle u, w \rangle \qquad (g \in \mathrm{GL}_a(\Q)).
\end{equation}
For a linear map $Y$ on $S_\kappa(\Q^a)$ let $Y^\dagger$ be its adjoint on $S_\nu(\Q^a)$, defined by $\langle
Y^\dagger u, w \rangle = \langle u, Y w \rangle$; for a linear map $Z$ on $S_\nu(\Q^a)$ let $Z^\ddagger$ be its adjoint on
$S_\kappa(\Q^a)$, defined by $\langle Z u, w \rangle = \langle u, Z^\ddagger w \rangle$. Then $(Y^\dagger)^\ddagger = Y$
and $\Tr Z^\ddagger = \Tr Z$.

\begin{lemma}\label{lem:inverse}
For every invertible $a \times a$ matrix $g$,
\[
  \det(g)^k\, S_\nu(g^{-1}) = S_\kappa(g)^\dagger \quad\text{and}\quad \det(g)^k\, S_\kappa(g^{-1}) = S_\nu(g)^\ddagger .
\]
In particular the entries of $\det(g)^k S_\nu(g^{-1})$ are polynomials in the entries of $g$.
\end{lemma}

\begin{proof}
By \eqref{eq:pairing} with $S_\nu(g) S_\nu(g^{-1}) = I$, one gets $\det(g)^k \langle S_\nu(g^{-1}) u, w\rangle = \langle
u, S_\kappa(g) w \rangle$ for all $u$ and $w$, which is the first identity. The second follows in the same way from
$\langle S_\nu(g) u, w\rangle = \det(g)^k \langle u, S_\kappa(g^{-1}) w \rangle$, which is \eqref{eq:pairing} applied to
$u$ and $S_\kappa(g^{-1}) w$. The right-hand sides are polynomial in $g$, since $S_\kappa(g)$ is.
\end{proof}

\subsection{The trace formula}

Let $a, b \ge 1$ and split a matrix $X$ of indeterminates of order $a + b$ as
\[
  X = \begin{pmatrix} A & B \\ C & D \end{pmatrix}
\]
with square blocks $A$ of order $a$ and $D$ of order $b$. For a partition $\nu$ and an integer $k \ge \nu_1$ put
$\widehat A^{(k)}_\nu = \det(A)^k S_\nu(A^{-1})$ and $\widehat D^{(k)}_\nu = \det(D)^k S_\nu(D^{-1})$, which are
polynomial by Lemma~\ref{lem:inverse}.

\begin{theorem}\label{thm:trace}
Let $m \ge 1$ and $e \ge 0$. Then
\[
  \det(A)^e \det(D)^e \det(X)^m = \sum_{\nu} (-1)^{|\nu|}\, s_{\nu'}(1^m)\,
  \Tr\bigl( \widehat A^{(m+e)}_\nu\, S_\nu(B)\, \widehat D^{(m+e)}_\nu\, S_\nu(C) \bigr),
\]
the sum over the partitions $\nu$ with at most $\min(a, b)$ parts and $\nu_1 \le m$. Here $S_\nu(B) \colon S_\nu(\Q^b)
\to S_\nu(\Q^a)$ and $S_\nu(C) \colon S_\nu(\Q^a) \to S_\nu(\Q^b)$, and the trace is taken on $S_\nu(\Q^a)$.
\end{theorem}

\begin{proof}
Both sides are polynomials, so it suffices to prove the identity when $A$ and $D$ are invertible. The Schur complement
gives $\det X = \det A \cdot \det(D - C A^{-1} B) = \det A \det D \det(I_b - Y)$ with $Y = D^{-1} C A^{-1} B$. By
\eqref{eq:cauchy} and functoriality,
\[
  \det(X)^m = \det(A)^m \det(D)^m \sum_\nu (-1)^{|\nu|}\, s_{\nu'}(1^m)\,
  \Tr\bigl(S_\nu(D^{-1}) S_\nu(C) S_\nu(A^{-1}) S_\nu(B)\bigr),
\]
where the trace is on $S_\nu(\Q^b)$ and the factor $S_\nu(A^{-1})$ acts on $S_\nu(\Q^a)$. The term vanishes if $\nu$ has
more than $a$ parts, since then $S_\nu(\Q^a) = 0$, and it vanishes if $\nu$ has more than $b$ parts or $\nu_1 > m$. Moving
the factors cyclically and multiplying by $\det(A)^e \det(D)^e$ gives the stated form.
\end{proof}

The theorem becomes a formula for coefficients because the four blocks have disjoint sets of variables. For matrices
$\alpha$ of order $a$ and $\delta$ of order $b$ with nonnegative integer entries, and with $a \le b$, define the linear
maps
\[
\begin{aligned}
  A_\nu &= [A^\alpha]\, \widehat A^{(m+e)}_\nu \ \text{on } S_\nu(\Q^a), &
  B_\nu &= [B^{J}]\, S_\nu(B) \colon S_\nu(\Q^b) \to S_\nu(\Q^a),\\
  D_\nu &= [D^\delta]\, \widehat D^{(m+e)}_\nu \ \text{on } S_\nu(\Q^b), &
  C_\nu &= [C^{J}]\, S_\nu(C) \colon S_\nu(\Q^a) \to S_\nu(\Q^b),
\end{aligned}
\]
where $[A^\alpha]$ takes the coefficient of $\prod_{i,j} A_{ij}^{\alpha_{ij}}$ in every matrix entry, and $J$ is the all-ones
matrix of the shape of $B$ or $C$.

\begin{corollary}\label{cor:coef}
Let $a \le b$ and $M = \begin{pmatrix} \alpha & J \\ J & \delta \end{pmatrix}$. Then
\[
  [x^M] \det(A)^e \det(D)^e \det(X)^m = (-1)^{ab} \sum_{\nu} s_{\nu'}(1^m)\, \Tr(A_\nu B_\nu D_\nu C_\nu),
\]
the sum over the partitions $\nu$ of $ab$ with at most $a$ parts and $\nu_1 \le m$.
\end{corollary}

\begin{proof}
Write the trace in Theorem~\ref{thm:trace} as a sum of products of four matrix entries, one from each factor. The
entries of $S_\nu(B)$ are homogeneous of degree $|\nu|$ in the variables of $B$, and the monomial $x^M$ has degree $ab$
in these variables, so only $|\nu| = ab$ contributes. Each of the four factors depends only on the variables of its own
block, so the coefficient of $x^M$ in a product of four entries is the product of the four coefficients. Summing gives
the trace of the product of the coefficient maps.
\end{proof}

Figure~\ref{fig:trace} shows the trace of Corollary~\ref{cor:coef} as a closed walk: each block of $X$ contributes one
map, and the walk passes through the two subspaces to which Lemma~\ref{lem:fixed} below reduces the trace.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small, >={Stealth[length=2mm]}]
  \begin{scope}[shift={(-5.2,-0.9)}]
    \fill[gray!25] (0,1.8) rectangle (0.8,1.0);
    \fill[gray!10] (0.8,1.8) rectangle (1.8,1.0);
    \fill[gray!10] (0,1.0) rectangle (0.8,0);
    \fill[gray!25] (0.8,1.0) rectangle (1.8,0);
    \draw (0,0) rectangle (1.8,1.8);
    \draw (0.8,0) -- (0.8,1.8); \draw (0,1.0) -- (1.8,1.0);
    \node at (0.4,1.4) {$A$}; \node at (1.3,1.4) {$B$};
    \node at (0.4,0.5) {$C$}; \node at (1.3,0.5) {$D$};
    \node[left] at (0,0.9) {$X =$};
    \node[font=\scriptsize, align=center] at (0.9,-0.45) {$a + b$};
  \end{scope}
  \node[draw, circle, minimum size=1.15cm] (Va) at (0,0) {$V_a$};
  \node[draw, circle, minimum size=1.15cm] (Vb) at (4.2,0) {$V_b$};
  \draw[->, thick] (Va) to[bend left=28] node[above] {$C_\nu$: coefficient of $\prod C_{ij}$} (Vb);
  \draw[->, thick] (Vb) to[bend left=28] node[below] {$B_\nu$: coefficient of $\prod B_{ij}$} (Va);
  \draw[->, thick] (Va.north west) to[out=135, in=225, looseness=7] node[left] {$A_\nu$} (Va.south west);
  \draw[->, thick] (Vb.north east) to[out=45, in=-45, looseness=7] node[right] {$D_\nu$} (Vb.south east);
  \node[font=\scriptsize, align=center, text width=3.2cm] at (0,-1.75) {$S_\nu(\Q^a)$, weight $(b, \dots, b)$,\\ fixed by permutations};
  \node[font=\scriptsize, align=center, text width=3.2cm] at (4.2,-1.75) {$S_\nu(\Q^b)$, weight $(a, \dots, a)$,\\ fixed by permutations};
\end{tikzpicture}
\caption{The four maps in the trace of Corollary~\ref{cor:coef}. The off-diagonal blocks take the coefficient of the
product of all their variables and map between the fixed subspaces $V_a$ and $V_b$ of Lemma~\ref{lem:fixed}. The
diagonal maps enter through their compressions $\pi_a A_\nu \pi_a$ and $\pi_b D_\nu \pi_b$ to these subspaces; in all
cases used below they preserve the subspaces, and the compressions are restrictions. For even $n = 2d$ the two off-diagonal maps coincide, and so do the two diagonal maps
(Theorem~\ref{thm:even}).}
\label{fig:trace}
\end{figure}

\subsection{Fixed subspaces}

The maps $B_\nu$ and $C_\nu$ have small rank, because the monomial $\prod_{i,j} B_{ij}$ is multiplied by a fixed
character under diagonal scaling of rows and columns and is invariant under their permutations. For a partition $\nu$ of $ab$ with at most $a$ parts let $V_a \subseteq
S_\nu(\Q^a)$ be the space of vectors of weight $(b, \dots, b)$ that are fixed by $S_\nu(P)$ for every permutation matrix
$P$ of order $a$, and define $V_b \subseteq S_\nu(\Q^b)$ in the same way with weight $(a, \dots, a)$ and permutation
matrices of order $b$. Let $\pi_a$ and $\pi_b$ be the projections onto $V_a$ and $V_b$ obtained by first projecting onto
the weight space and then averaging over the permutation matrices.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:fixed}
\begin{enumerate}[label=(\arabic*)]
\item $B_\nu = \pi_a B_\nu \pi_b$ and $C_\nu = \pi_b C_\nu \pi_a$.
\item If $\alpha$ has all row and column sums equal and $P \alpha P^{\mathsf T} = \alpha$ for every permutation matrix $P$,
then $A_\nu$ commutes with the action of the diagonal matrices and of the permutation matrices, so it maps $V_a$ into
itself. The same holds for $D_\nu$ and $\delta$.
\item Under the hypotheses of (2) for $\alpha$ and $\delta$, $\Tr(A_\nu B_\nu D_\nu C_\nu)$ is the trace of the
product of the restrictions of $A_\nu$, $B_\nu$, $D_\nu$ and $C_\nu$ to $V_a$ and $V_b$. In general it is the trace of
the product of $B_\nu$, $C_\nu$ and the compressions $\pi_a A_\nu \pi_a$, $\pi_b D_\nu \pi_b$; in particular the term
of $\nu$ vanishes unless $V_a \ne 0$ and $V_b \ne 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For diagonal matrices $t$ of order $a$ and $s$ of order $b$, functoriality gives $S_\nu(tBs) = S_\nu(t)
S_\nu(B) S_\nu(s)$. The substitution $B \mapsto tBs$ multiplies the monomial $\prod_{i,j} B_{ij}$ by $\prod_i t_i^b
\prod_j s_j^a$, so $S_\nu(t) B_\nu S_\nu(s) = \prod_i t_i^b \prod_j s_j^a\, B_\nu$. Applied to weight vectors this shows
that $B_\nu$ kills every weight space except the one of weight $(a, \dots, a)$, and that its image lies in the weight
space of weight $(b, \dots, b)$. In the same way, for permutation matrices $P$ and $Q$ the substitution $B \mapsto PBQ$
fixes the monomial, so $S_\nu(P) B_\nu S_\nu(Q) = B_\nu$, and averaging over $P$ and $Q$ gives the claim. The argument for
$C_\nu$ is the same.

(2) For an invertible matrix $h$ of order $a$, the substitution $A \mapsto h A h^{-1}$ changes $\widehat A^{(k)}_\nu$
into $S_\nu(h) \widehat A^{(k)}_\nu S_\nu(h)^{-1}$. For $h$ diagonal it multiplies $A^\alpha$ by $\prod_i h_i^{r_i -
c_i}$, where $r_i$ and $c_i$ are the row and column sums of $\alpha$, and this factor is $1$. For $h$ a permutation matrix
it maps $A^\alpha$ to $A^{h^{\mathsf T} \alpha h}$, which is $A^\alpha$ by assumption. Hence taking the coefficient of
$A^\alpha$ commutes with conjugation by these $h$.

(3) By (1), $A_\nu B_\nu D_\nu C_\nu = A_\nu \pi_a B_\nu \pi_b D_\nu \pi_b C_\nu \pi_a$, and by (2) the maps $\pi_a A_\nu
\pi_a$ and $\pi_b D_\nu \pi_b$ are the restrictions. Cyclic invariance of the trace finishes the proof.
\end{proof}

\begin{remark}\label{rem:plethysm}
The dimension of $V_a$ is the plethysm coefficient $\langle s_\nu, h_a[h_b] \rangle$, the multiplicity of
$S_\nu(\Q^N)$ in $\mathrm{Sym}^a(\mathrm{Sym}^b \Q^N)$ for large $N$, and likewise $\dim V_b = \langle s_\nu, h_b[h_a]
\rangle$. Indeed, $\mathrm{Sym}(\Q^N \otimes \Q^a) \cong \bigoplus_\nu S_\nu(\Q^N) \otimes S_\nu(\Q^a)$ as a module over
$\mathrm{GL}_N \times \mathrm{GL}_a$, since both sides have the same character by the Cauchy identity
\cite[Chapter~I, (4.3)]{Macdonald}. The part of weight $(b, \dots, b)$ for the diagonal matrices of $\mathrm{GL}_a$ is
$(\mathrm{Sym}^b \Q^N)^{\otimes a}$, on which the permutation matrices of order $a$ permute the tensor factors, and
taking invariants gives $\mathrm{Sym}^a(\mathrm{Sym}^b \Q^N) \cong \bigoplus_\nu S_\nu(\Q^N) \otimes V_a$. The
computation therefore takes place on the multiplicity spaces of the plethysms $h_a[h_b]$ and $h_b[h_a]$, which appear in
Foulkes's conjecture and in the work of Kumar and Landsberg \cite{KL}.
\end{remark}

The hypotheses of (2) hold for $\alpha = J_a$ and $\alpha = J_a - I_a$, the only cases needed below. The dimensions of
$V_a$ and $V_b$ are far smaller than those of the Schur modules, and they are what the computation has to handle
(Section~\ref{sec:comp}).

\subsection{Odd order}

For odd $n = 2a + 1$ put $b = a + 1$ and apply Corollary~\ref{cor:coef} with $m = n - 1 = 2a$, $e = 0$, $\alpha =
J_a - I_a$ and $\delta = J_b - I_b$. Then $M = J_n - I_n$, and $(-1)^{ab} = 1$ since $ab = a(a+1)$ is even. With
Lemma~\ref{lem:at}(1) this gives the formula used for $n = 11, 13, 15$.

\begin{proposition}\label{prop:odd}
For odd $n = 2a + 1$,
\[
  (-1)^{\binom n2}\,(n-1)!\,\AT(n) = \sum_\nu s_{\nu'}(1^{n-1})\, \Tr(A_\nu B_\nu D_\nu C_\nu),
\]
the sum over the partitions $\nu$ of $a(a+1)$ with at most $a$ parts and $\nu_1 \le n - 1$, where $A_\nu$ and
$D_\nu$ take the coefficient of all off-diagonal variables of the diagonal blocks in $\det(A)^{n-1} S_\nu(A^{-1})$ and
$\det(D)^{n-1} S_\nu(D^{-1})$.
\end{proposition}

\subsection{Even order: two formulas}

For even $n = 2d$ both blocks have order $d$, and $B_\nu$ and $C_\nu$ are the same map. For a partition $\nu$ of $d^2$
with at most $d$ parts and $\nu_1 \le n$ put
\[
  \Theta_\nu = [X^{J_d}]\, S_\nu(X), \qquad \widehat\Theta_\nu = [X^{J_d}]\, \det(X)^n S_\nu(X^{-1}), \qquad
  T_\nu = \Tr\bigl( (\widehat\Theta_\nu \Theta_\nu)^2 \bigr),
\]
where $X$ is a $d \times d$ matrix of indeterminates and both maps act on $S_\nu(\Q^d)$. I call $T_\nu$ the \emph{block
trace} of $\nu$. The first formula below is Corollary~\ref{cor:coef} applied to $c_n(J_n)$. The second one starts from
$c_{n-1}(J_n - I_n)$ and moves the missing diagonal into the two diagonal blocks.

\begin{lemma}\label{lem:jackson}
For even $n = 2d$, split into blocks of order $d$,
\[
  [x^{J_n}] \det(A) \det(D) \det(X)^{n-1} = (d!)^2\, c_{n-1}(J_n - I_n).
\]
\end{lemma}

\begin{proof}
Expanding $\det A$ and $\det D$ into permutations gives
\[
  [x^{J_n}] \det(A) \det(D) \det(X)^{n-1} = \sum_{\sigma, \tau} \sgn\sigma \sgn\tau\; c_{n-1}\bigl(J_n - (P_\sigma \oplus
  P_\tau)\bigr),
\]
the sum over the permutations $\sigma$ and $\tau$ of $d$ symbols. Let $\rho = \sigma \oplus \tau$ be the permutation of
$\{1, \dots, n\}$ that acts as $\sigma$ on the first $d$ and as $\tau$ on the last $d$ symbols. Then $J_n - (P_\sigma
\oplus P_\tau) = P_\rho (J_n - I_n)$, since $P_\rho J_n = J_n$. Permuting the rows of $X$ by $\rho$ multiplies $\det X$ by $\sgn\rho$ and only renames
the variables, so $c_{n-1}(P_\rho(J_n - I_n)) = (\sgn\rho)^{n-1} c_{n-1}(J_n - I_n) = \sgn\sigma \sgn\tau\,
c_{n-1}(J_n - I_n)$, because $n - 1$ is odd. Each of the
$(d!)^2$ terms of the sum therefore equals $c_{n-1}(J_n - I_n)$.
\end{proof}

Together with Corollary~\ref{cor:coef}, the two starting points give two formulas in the same block traces.

\begin{theorem}\label{thm:even}
For even $n = 2d$,
\[
\begin{aligned}
  (-1)^{\binom n2 + d}\, n!\,(n-1)!\,\AT(n) &= \sum_{\nu_1 \le n} s_{\nu'}(1^n)\, T_\nu,\\
  (-1)^{\binom n2 + d}\, (d!)^2\,(n-1)!\,\AT(n) &= \sum_{\nu_1 \le n-1} s_{\nu'}(1^{n-1})\, T_\nu,
\end{aligned}
\]
both sums over partitions $\nu$ of $d^2$ with at most $d$ parts.
\end{theorem}

\begin{proof}
For the first formula apply Corollary~\ref{cor:coef} with $a = b = d$, $m = n$, $e = 0$ and $\alpha = \delta = J_d$. Then
$M = J_n$, the maps $A_\nu$ and $D_\nu$ are both $\widehat\Theta_\nu$, and $B_\nu$ and $C_\nu$ are both $\Theta_\nu$, so
the trace is $T_\nu$. The sign is $(-1)^{d^2} = (-1)^d$, and Lemma~\ref{lem:at}(2) gives the left side. For the second
formula take $m = n - 1$ and $e = 1$ instead. Since $m + e = n$, the maps $A_\nu$, $B_\nu$, $C_\nu$, $D_\nu$ are the same
as before, so the traces are again $T_\nu$, while the weights become $s_{\nu'}(1^{n-1})$ and the sum runs over $\nu_1 \le
n - 1$. Lemma~\ref{lem:jackson} and Lemma~\ref{lem:at}(1) give the left side.
\end{proof}

The second formula needs only the partitions with at most $n - 1$ columns; I used it for $n = 16$. For $n = 14$ the two formulas give a linear relation
among the block traces that the computation satisfies (Section~\ref{sec:checks}).

Finally, the block traces come in pairs. For a partition $\nu$ of $d^2$ with at most $d$ parts and $\nu_1 \le n$ let
$\nu^c = (n - \nu_d, \dots, n - \nu_1)$ be its complement in the $d \times n$ rectangle; it is again a partition of $nd -
d^2 = d^2$.

\begin{lemma}\label{lem:complement}
$T_{\nu^c} = T_\nu$ and $s_{(\nu^c)'}(1^n) = s_{\nu'}(1^n)$.
\end{lemma}

\begin{proof}
Use the pairing \eqref{eq:pairing} between $S_\nu(\Q^d)$ and $S_{\nu^c}(\Q^d)$ with $k = n$. Taking the coefficient of
$X^{J_d}$ in Lemma~\ref{lem:inverse} gives $\widehat\Theta_\nu = \Theta_{\nu^c}^\dagger$ and $\widehat\Theta_{\nu^c} =
\Theta_\nu^\ddagger$, since adjoints are linear in the map. Hence
\[
  T_\nu = \Tr\bigl((\Theta_{\nu^c}^\dagger \Theta_\nu)^2\bigr) = \Tr\Bigl(\bigl((\Theta_{\nu^c}^\dagger
  \Theta_\nu)^2\bigr)^\ddagger\Bigr) = \Tr\bigl((\Theta_\nu^\ddagger \Theta_{\nu^c})^2\bigr) = T_{\nu^c},
\]
using $\Tr Z^\ddagger = \Tr Z$, $(Z_1 Z_2)^\ddagger = Z_2^\ddagger Z_1^\ddagger$ and $(Y^\dagger)^\ddagger = Y$. For the
weights, $(\nu^c)'$ is the complement of $\nu'$ in the $n \times d$ rectangle, so $S_{(\nu^c)'}(\Q^n)$ is the dual of
$S_{\nu'}(\Q^n)$ twisted by the $d$-th power of the determinant, and the two dimensions agree.
\end{proof}

One computation therefore serves both members of a complementary pair.
In the second formula of Theorem~\ref{thm:even} a pair can contribute only one of its members, namely when the other
one has $n$ columns; its block trace is still needed.

For $n = 6$ the partitions of $9$ with at most $3$ parts, $\nu_1 \le 6$ and nonzero fixed subspaces are $(6,3)$, which
is its own complement, and the
complementary pair $(5,2,2)$, $(4,4,1)$. The program gives $T_{(6,3)} = 5308416$ and $T_{(5,2,2)} = T_{(4,4,1)} = 82944$.
The weights $s_{\nu'}(1^6)$ are $20$, $560$, $560$, and the first formula of Theorem~\ref{thm:even} gives
$(20 \cdot 5308416 + 2 \cdot 560 \cdot 82944)/(6!\,5!) = 2304 = \AT(6)$. The second formula omits $(6,3)$, which has $6$
columns; with the weights $s_{\nu'}(1^5) = 50$ and $70$ it gives $(50 + 70) \cdot 82944/((3!)^2\,5!) = 2304$ as well.

The maps have rational entries, but the traces are integers. The proof compares the term of $\nu$ in
Theorem~\ref{thm:trace} with a Schur polynomial and uses Gauss's lemma.

\begin{lemma}\label{lem:integral}
Every trace $\Tr(A_\nu B_\nu D_\nu C_\nu)$ in Corollary~\ref{cor:coef} is an integer. In particular the block traces
$T_\nu$ and the traces in Proposition~\ref{prop:odd} are integers.
\end{lemma}

\begin{proof}
Let $P_\nu = \Tr\bigl(\widehat A^{(m+e)}_\nu S_\nu(B) \widehat D^{(m+e)}_\nu S_\nu(C)\bigr)$ be the polynomial in the
term of $\nu$ in Theorem~\ref{thm:trace}. By the proof of Corollary~\ref{cor:coef}, $\Tr(A_\nu B_\nu D_\nu C_\nu)$ is the
coefficient of $x^M$ in $P_\nu$, so it suffices to show that $P_\nu$ has integer coefficients. For invertible $A$ and
$D$, $P_\nu = \det(A)^{m+e}\det(D)^{m+e} s_\nu(Y)$ with $Y = D^{-1}CA^{-1}B$, because $A^{-1}BD^{-1}C$ and $Y$ have the
same nonzero eigenvalues and $\nu$ has at most $\min(a,b)$ parts. By the Jacobi--Trudi identity
\cite[Chapter~I, (3.5)]{Macdonald}, $s_\nu$ is a polynomial with integer coefficients in the elementary symmetric
functions, and the $i$-th elementary symmetric function of the eigenvalues of $Y$ is a polynomial with integer
coefficients in the entries of $Y$. The entries of $Y$ are polynomials with integer coefficients divided by
$\det(A)\det(D)$, by Cramer's rule. Hence $P_\nu = F/(\det(A)\det(D))^s$ for some $s \ge 0$ and some polynomial $F$ with
integer coefficients. Since $P_\nu$ is a polynomial and $\det(A)\det(D)$ is a primitive polynomial with integer
coefficients, Gauss's lemma shows that $P_\nu$ has integer coefficients.
\end{proof}

Lemma~\ref{lem:integral} does not bound the size of a single trace. The next lemma does; it makes the reconstruction of
single block traces from their residues unique (Section~\ref{sec:conclusion}). Write $H_\lambda$ for the product of the
hook lengths of a partition $\lambda$, so that $f^\lambda = |\lambda|!/H_\lambda$ is the number of standard Young
tableaux of shape $\lambda$.

\begin{lemma}\label{lem:tracebound}
In Corollary~\ref{cor:coef} let $\alpha$ and $\delta$ be $(0,1)$-matrices, and let $\kappa_a$ and $\kappa_b$ be the
complements of $\nu$ in the $a \times (m+e)$ and the $b \times (m+e)$ rectangle. Then
\[
  \Tr(A_\nu B_\nu D_\nu C_\nu)^2 \le H_\nu^2\, H_{\kappa_a}\, H_{\kappa_b} .
\]
In particular $|T_\nu| \le H_\nu H_{\nu^c}$ for even $n$.
\end{lemma}

\begin{proof}
Realise $S_\lambda(\mathbb R^k)$ as the image of a fixed Young symmetriser in $(\mathbb R^k)^{\otimes |\lambda|}$, with
the inner product of the tensor power, and use orthonormal bases of these real spaces; they are also orthonormal for
the Hermitian inner product on the complexification $S_\lambda(\mathbb C^k)$. Traces and coefficients do not depend on
the bases. Since $(g^{\otimes d})^{\mathsf T} = (g^{\mathsf T})^{\otimes d}$
and the images are invariant, $S_\lambda(g)^{\mathsf T} = S_\lambda(g^{\mathsf T})$ for every $k' \times k$ matrix $g$.
The entries of the matrix $B_\nu$ are the coefficients of $u = \prod_{i,j} B_{ij}$ in the entries of $S_\nu(B)$.
Hence, for a second $a \times b$ matrix $B'$ of variables and with the Hilbert--Schmidt norm $\|\cdot\|$,
\[
  \|B_\nu\|^2 = [u(B)\, u(B')] \Tr\bigl(S_\nu(B)\, S_\nu(B')^{\mathsf T}\bigr) = [u(B)\, u(B')]\, s_\nu(B B'^{\mathsf T}) .
\]
By the Frobenius formula $\sum_{\lambda} f^\lambda s_\lambda = p_1^{ab}$, the sum over the partitions $\lambda$ of $ab$
\cite[Chapter~I, Section~7]{Macdonald}, and $[u(B)\, u(B')] \Tr(BB'^{\mathsf T})^{ab} = (ab)!$. All terms
$f^\lambda \|B_\lambda\|^2$ of the resulting sum are nonnegative, so $f^\nu \|B_\nu\|^2 \le (ab)!$, that is $\|B_\nu\|^2
\le H_\nu$. The same holds for $C_\nu$.

By Lemma~\ref{lem:inverse}, $A_\nu$ is the adjoint, with respect to the pairing \eqref{eq:pairing}, of the coefficient
of $A^\alpha$ in $S_{\kappa_a}(A)$. In the orthonormal bases let $F$ be the matrix of the pairing; the adjoint of $Y$ is
$(F Y F^{-1})^{\mathsf T}$. For a unitary $g$ the maps $S_\nu(g)$ and $S_{\kappa_a}(g)$ are unitary, and
\eqref{eq:pairing} shows that $F^* F$ commutes with $S_{\kappa_a}(g)$. By Schur's lemma $F^*F$ is a multiple of the
identity, so $F$ is a multiple of an orthogonal matrix and taking adjoints preserves $\|\cdot\|$. Since $A^\alpha$ is a
product of distinct variables, the argument for $B_\nu$ gives $\|A_\nu\|^2 \le H_{\kappa_a}$, and in the same way
$\|D_\nu\|^2 \le H_{\kappa_b}$. Finally $|\Tr(XY)| \le \|X\|\,\|Y\|$ and $\|XY\| \le \|X\|\,\|Y\|$.
\end{proof}

\section{The computation}\label{sec:comp}

By Proposition~\ref{prop:odd} and Theorem~\ref{thm:even}, $\AT(n)$ is a weighted sum of traces, one for each
partition $\nu$, and each trace is a product of four maps between the fixed subspaces of Lemma~\ref{lem:fixed}. The
program computes these traces modulo several primes and combines the weighted sums by the Chinese remainder theorem.
By Lemma~\ref{lem:fixed}(3) the term of $\nu$ vanishes unless $V_a$ and $V_b$ are both nonzero, so only these
partitions are treated. Counts of partitions and statistics of block traces in this paper refer to the partitions in
the summation range of the formula used whose fixed subspaces are both nonzero; for $n = 16$ the complements with $16$
columns, which are needed for the traces, are counted as well.

\subsection{One trace}

For each partition $\nu$ the program needs bases of the fixed subspaces $V_a$ and $V_b$ and the matrices of the four maps
in these bases. It never writes down a whole Schur module or a whole weight space.

\emph{Bases.} The Schur modules are described in Gelfand--Tsetlin coordinates \cite{Molev}, in which the generators of
the Lie algebra act by explicit rational matrices and the contravariant form is diagonal. The program builds bases of
the fixed subspaces recursively along the chain $\mathrm{GL}_1 \subset \mathrm{GL}_2 \subset \dots$, adding one
coordinate (one \emph{colour}) at a time and keeping only the vectors fixed by the permutations inside each block of consecutive colours of equal
content (Appendix~\ref{sec:algo}). For each fixed subspace of dimension $q$ it selects $q$ Gelfand--Tsetlin patterns at which the basis has an
invertible coordinate matrix, and every map into that subspace is determined from its values there by solving one
linear system.

\emph{Off-diagonal blocks.} The program extracts the coefficient of $\prod_{i,j} C_{ij}$ in $S_\nu(C)$ one row of $C$ at a
time: for one row this is a product of root operators, applied after embedding into a module with one more colour,
followed by branching back along the chain and projection onto the next fixed subspace. Each step changes only one row
of a Gelfand--Tsetlin pattern, so no sum over a whole intermediate weight space occurs. The map $B_\nu$ is the adjoint
of $C_\nu$ with respect to the diagonal forms; for even $n$ both are $\Theta_\nu$, and the program checks that this
matrix is self-adjoint.

\emph{Diagonal blocks.} By Lemma~\ref{lem:inverse}, $A_\nu$ is the adjoint, with respect to the pairing
\eqref{eq:pairing}, of the coefficient map of $S_\kappa(A)$ for the complementary partition $\kappa$ in the
$a \times k$ rectangle ($k = n$ for even, $k = n - 1$ for odd $n$); for odd $n$ this map takes the coefficient of the
off-diagonal variables only and is extracted row by row in the same way. The program computes the matrix $F$ of the
pairing recursively along the same chain and obtains the diagonal maps as adjoints (Appendix~\ref{sec:algo}). For even
$n$ this gives $T_\nu = \Tr\bigl(((F^{\mathsf T})^{-1}\Theta_{\nu^c}^{\mathsf T} F^{\mathsf T} \Theta_\nu)^2\bigr)$, which by
Lemma~\ref{lem:complement} is also $T_{\nu^c}$. The faster kernels for $n = 15, 16$ accumulate the trace block by block
without forming the largest products in full.

\subsection{Arithmetic}

All maps have rational entries. The denominators come from the Gelfand--Tsetlin formulas and from the inverses of the
coordinate and pairing matrices. The program works modulo primes $p$ and stops if a number it divides by is $0$
modulo $p$ or a matrix it inverts is singular modulo $p$.

Dense matrix products are carried out in IEEE double precision with the BLAS library. This is exact under a bound
that the program checks before every call: if both factors have nonnegative integer entries below $B_1$ and $B_2$ and
the inner dimension $k$ satisfies $k B_1 B_2 < 2^{53}$, then every product and every partial sum is an integer below
$2^{53}$ and is represented exactly, in any order of summation. For the primes below $2^{16}$ used for $n = 15, 16$ this
allows $k \le 2097280$ in a single product. For the $31$-bit primes used for $n \le 14$ every residue is split into
two $16$-bit halves and each product is formed from three products of halves, which allows $k \le 932105$. Every
result is checked to be an integer in range before it is reduced modulo $p$. The kernels also contain scalar code
paths without floating point, which were used as a check (Section~\ref{sec:checks}).

The weights $s_{\nu'}(1^m)$ are computed from Weyl's dimension formula, and independently from the hook-content formula
\cite[Chapter~I, Section~3]{Macdonald} by the verifier described at the end of this section. The value of $\AT(n)$ modulo $p$ is the
weighted sum of the traces, divided by the factorials on the left of Proposition~\ref{prop:odd} or
Theorem~\ref{thm:even} and multiplied by the sign there. The residues for several primes are combined by the Chinese
remainder theorem into the unique integer of absolute value less than half the product of the primes. For $n \le 14$
this integer is $\AT(n)$ as soon as the product exceeds twice the bound of Lemma~\ref{lem:bound}. For $n = 15, 16$ the
program reconstructs in the same way the quotient $\AT(n)/d$ by the divisor $d$ of Corollary~\ref{cor:divisor}, under
the bound of Lemma~\ref{lem:half} divided by $d$. For $n = 15$ the moduli are $14$ primes and $13^2$: Berndsen's theorem
\cite[Thm.~2.25]{Berndsen} with $p = 13$ (Table~\ref{tab:lit}) gives $\AT(15)/13 \equiv 5 \pmod{13}$, hence $\AT(15)
\equiv 65 \pmod{13^2}$; since $d \equiv 28 \pmod{13^2}$, the quotient satisfies $\AT(15)/d \equiv 117 \pmod{13^2}$. For $n = 11, 12, 13, 15, 16$ one further prime, not used for the reconstruction, served as a
control: the reconstructed integer has the residue computed for that prime. For $n = 14$ a ninth prime was first used
in this way and then included in the final reconstruction, which therefore has no control prime; there the two
formulas of Theorem~\ref{thm:even} serve as a check (Section~\ref{sec:checks}).

\subsection{The runs}\label{sec:runs}

Table~\ref{tab:runs} lists the formulas, the primes and the sizes of the runs. For $n = 15, 16$ faster kernels were
written. For $n = 16$ the second formula of Theorem~\ref{thm:even} needs the block
traces of all partitions with at most $15$ columns. Together with their complements, which are needed for the traces
by Lemma~\ref{lem:complement}, these partitions form $7377$ complementary pairs, $310$ of them consisting of one
self-complementary partition, so $2 \cdot 7377 - 310 = 14444$ partitions in all; the program computed one trace for each
pair. With the
first formula the plan for $n = 16$ would need $8527$ complementary pairs, and its largest fixed subspace would have
dimension $58957$ instead of $19595$; the sum of the cubes of the dimensions, a measure of the dense linear algebra,
is smaller by a factor of about $16$ for the second formula. These are sizes of the plans, not measured running
times.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rlrrlrrr}
\toprule
$n$ & formula & bound & divisor & primes & partitions & largest basis & time \\
\midrule
$11$ & Prop.~\ref{prop:odd} & $125.3$ & & $5 + 1$ ($155.0$ bits) & $57$ & $44$ & $1.3$ s \\
$12$ & Thm.~\ref{thm:even}, first & $162.8$ & & $6 + 1$ ($186.0$ bits) & $494$ & $44$ & $7.4$ s \\
$13$ & Prop.~\ref{prop:odd} & $206.1$ & & $7 + 1$ ($217.0$ bits) & $424$ & $867$ & $7.5$ min \\
$14$ & Thm.~\ref{thm:even}, first & $255.5$ & & $9$ ($279.0$ bits) & $2937$ & $987$ & $33$ min \\
$15$ & Prop.~\ref{prop:odd} & $305.2$ & $75.8$ & $14 + 1$ ($224.0$ bits) & $2550$ & $9277$ & $4.9$ h \\
$16$ & Thm.~\ref{thm:even}, second & $351.4$ & $81.1$ & $17 + 1$ ($272.0$ bits) & $14444$ & $19595$ & $3$ to $4$ d \\
\bottomrule
\end{tabular}
\caption{The runs. ``Bound'' is $\log_2$ of the bound of Lemma~\ref{lem:bound}, for $n = 15, 16$ of Lemma~\ref{lem:half};
``divisor'' is $\log_2$ of the divisor of Corollary~\ref{cor:divisor}. ``Primes'' gives the number of primes used for
the reconstruction plus the control prime, and in brackets $\log_2$ of the product of the primes used for the
reconstruction; the reconstruction is unique when these
bits and those of the divisor together exceed the bound by at least one bit (for $n = 15$ with the $7.4$ bits of the
modulus $13^2$). For $n = 11$ to $14$ the primes are the largest primes below $2^{31}$, for
$n = 15, 16$ primes between $58957$ and $65536$. ``Partitions'' counts the partitions $\nu$ whose trace was computed;
for $n = 16$ these are the $11056$ partitions with at most $15$ columns and the $3388$ complements needed for their
traces. ``Largest basis'' is the largest dimension of a fixed subspace in the recursion. The times for $n \le 14$ are
wall-clock times on one workstation (Apple M5 Max, 18 cores, 64 GiB); for $n = 15$ the time is the sum over all primes
of the kernel times with up to $12$ threads, for $n = 16$ the approximate elapsed time of all fields together,
not a measured running time of the kernels.}
\label{tab:runs}
\end{table}

The bound of Lemma~\ref{lem:bound} exceeds the true values, for which $\log_2 |\AT(n)|$ lies between $83.0$ and
$252.5$ for $11 \le n \le 16$, by $42$ to $121$ bits. For $n = 15, 16$ the bits of the primes alone stay below the bound; the divisors of Corollary~\ref{cor:divisor},
the smaller bound of Lemma~\ref{lem:half} and, for $n = 15$, Berndsen's congruence close this gap.

The program and the residues of every block trace modulo every prime of Table~\ref{tab:runs} are available in the
repository \url{https://github.com/totallyunknown/alon-tarsi-constants}. The program contains a verifier that does not run the kernels: it reads the stored
residues of the block traces and, in exact integer arithmetic, recomputes the plans and the weights (the latter by the
hook-content formula), checks that the traces cover all partitions and, for even $n$, that complementary partitions
have equal traces, checks that the normalised weighted sum of the traces of every field is the stored residue of
$\AT(n)$, and repeats the reconstruction described above. It does not recompute any trace; every single field can be
recomputed with the kernels and compared with the stored residues. A second command reconstructs every single block
trace of even $n \le 14$ as an integer from the stored residues, and checks both formulas of Theorem~\ref{thm:even}
and the statements of Section~\ref{sec:conclusion} about signs and divisors.

\section{Checks and remarks}\label{sec:checks}

\subsection{Known values and internal checks}

The program reproduces the known values: run from scratch, it gives $\AT(n)$ for $3 \le n \le 10$ as in
Table~\ref{tab:all}, in agreement with Berndsen \cite[Table~2.2]{Berndsen} and the OEIS \cite{OEIS}. Besides the
control primes of Section~\ref{sec:comp}, several internal checks passed. For even $n \le 14$ all block traces were computed and
are determined as integers (Section~\ref{sec:conclusion}); with them both formulas of Theorem~\ref{thm:even} give the
same value of $\AT(n)$. The faster
kernels used for $n = 15, 16$ agree with the reference kernel modulo $65521$ for $n = 6, 8, 12, 14$ (even kernel) and
$n = 9, 13$ (odd kernel), and for $n = 8, 12, 14$ the even kernel reproduces every single block trace. The kernels
without floating point give the same traces as the BLAS versions for the whole computations of $\AT(11)$ and
$\AT(12)$ and, modulo $65521$, for $8 \le n \le 14$. Finally, the kernels of the published program reproduce $\AT(n)$
for $n \le 12$, whole fields of block traces for $n = 12, 14$, and single block traces of $n = 15$ and of six
complementary pairs of $n = 16$, with fixed subspaces of dimension up to $10021$.

\subsection{Congruences from the literature}

Table~\ref{tab:lit} lists results from the literature that determine the values modulo small numbers. Except for the
divisibility of Stones and Wanless at $n = 16$ (Corollary~\ref{cor:divisor}) and Berndsen's congruence at $n = 15$
(Section~\ref{sec:comp}), none of them entered the final reconstruction, so each is an independent test, and all hold. They test the values only modulo small
prime powers.

\begin{table}[ht]
\centering
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{8.2cm}l}
\toprule
source & statement & checked at \\
\midrule
Drisko \cite[Thm.~4]{Drisko98} & $\AT(p) \equiv (-1)^{(p-1)/2} \pmod p$ & $n = 11, 13$ \\ \addlinespace
Drisko \cite[Thm.~9]{Drisko97} & $L_{p+1}^e - L_{p+1}^o \equiv (-1)^{(p+1)/2} p^2 \pmod{p^3}$ & $n = 12, 14$ \\ \addlinespace
Glynn \cite[Thm.~3.2]{Glynn} & $L_{p-1}^e - L_{p-1}^o \equiv (-1)^{(p-1)/2} \pmod p$ & $n = 12, 16$ \\ \addlinespace
Berndsen \cite[Thm.~2.25]{Berndsen} & $p \mid \AT(p+2)$ and $\AT(p+2)/p \equiv (-1)^{(p-1)/2}\bigl(1 - \sum_{k<p} k!/2^k\bigr)
  \pmod p$ & $n = 13$; used at $15$ \\ \addlinespace
Juenemann \cite[Thms.~1.1, 1.4]{AT26} & $U_{p+3}/p \equiv -6(4K_6(p) - 5) \pmod p$ for $p \ge 5$ and
  $U_{p+2}/p \equiv K_2(p) - 1 \pmod p$, where $U_n = (-1)^{\binom n2}\AT(n)$ and $K_c(p) = \sum_{j<p} j!\,c^{-j}$
  & $n = 13, 14, 16$ \\ \addlinespace
Stones, Wanless \cite[(1.8), Thms.~3.6, 3.8]{SW12} & for even $n$: $t \mid \AT(n)$ for $2 \le t \le n-1$, except
  $t = n-1$ prime, where $t \nmid \AT(n)$; $n \mid \AT(n)$ for composite $n$ & $n = 12, 14$ \\ \addlinespace
Berndsen \cite[Thm.~2.14]{Berndsen} & $k! \mid \AT(2k)$ and $\gcd(k!\,(k-1)!\,\AT(k), (k+1)!) \mid \AT(2k+1)$ &
  $11 \le n \le 14$ \\
\bottomrule
\end{tabular}
\caption{Congruences from the literature, $p$ an odd prime.}
\label{tab:lit}
\end{table}

\subsection{Reduced squares}

A Latin square is \emph{reduced} if its first row and its first column are in natural order. Let $R_n^e$ and $R_n^o$ be
the numbers of even and odd reduced Latin squares of order $n$. For even $n$ one has $R_n^e - R_n^o = \AT(n)$
\cite[(1.8)]{SW12}, but for odd $n$ the difference $R_n^e - R_n^o$ is a different quantity. Aharoni and Loebl
\cite[Theorem~3.3]{AL} proved that $L_{n-1}^e - L_{n-1}^o = (n-1)!\,(R_n^e - R_n^o)$ for odd $n \ge 3$. Together with
$L_{n-1}^e - L_{n-1}^o = (n-1)!\,(n-2)!\,\AT(n-1)$ \cite[(2)]{Drisko98} this gives the following.

\begin{corollary}\label{cor:reduced}
For odd $n \ge 3$, $R_n^e - R_n^o = (n-2)!\,\AT(n-1)$. In particular $R_{13}^e - R_{13}^o = 11!\,\AT(12)$,
$R_{15}^e - R_{15}^o = 13!\,\AT(14)$ and $R_{17}^e - R_{17}^o = 15!\,\AT(16)$, with the values of Table~\ref{tab:all}.
\end{corollary}

For $n = 9$ this gives $7!\,\AT(8) = 31302667468800$, the value listed by Stones and Wanless \cite[p.~7]{SW12}.

\subsection{Arithmetic of the values}

Table~\ref{tab:fact} gives the prime factorisations. They show large powers of $2$: for even $n \le 16$ the exponent of
$2$ in $L_n^e - L_n^o$ equals $\binom n2$, except at $n = 10$ and $n = 14$, where it is larger by $3$ and $5$
(Figure~\ref{fig:valuation}). Berndsen observed that $(n-2)!$ divides $\AT(n)$ for $n \le 10$ \cite[p.~20]{Berndsen};
this still holds for all $n \le 16$. All known values of $\AT(n)$ for even $n$ are positive, while for odd $n$ the sign
varies: $\AT(n) < 0$ for $n = 3, 5, 13, 15$ and $\AT(n) > 0$ for $n = 7, 9, 11$. From $n = 10$ on, every value has
prime factors larger than $n$, and none of them appears at two different orders $n \le 16$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rl}
\toprule
$n$ & factorisation of $\AT(n)$ \\
\midrule
$2$ & $1$ \\
$3$ & $-1$ \\
$4$ & $2^2$ \\
$5$ & $-2^3\cdot 3$ \\
$6$ & $2^8\cdot 3^2$ \\
$7$ & $2^{13}\cdot 3^2\cdot 5$ \\
$8$ & $2^{17}\cdot 3^6\cdot 5\cdot 13$ \\
$9$ & $2^{21}\cdot 3^7\cdot 5\cdot 7\cdot 13$ \\
$10$ & $2^{33}\cdot 3^9\cdot 5^4\cdot 7\cdot 37$ \\
$11$ & $2^{40} \cdot 3^{11} \cdot 5^2 \cdot 7^2 \cdot 41513$ \\
$12$ & $2^{48} \cdot 3^{14} \cdot 5^3 \cdot 7 \cdot 103 \cdot 541 \cdot 162143$ \\
$13$ & $-2^{58} \cdot 3^{15} \cdot 5^3 \cdot 7 \cdot 11 \cdot 1837199489431$ \\
$14$ & $2^{75} \cdot 3^{21} \cdot 5^5 \cdot 7^3 \cdot 11 \cdot 4111 \cdot 1255057957$ \\
$15$ & $-2^{86} \cdot 3^{22} \cdot 5^6 \cdot 7^2 \cdot 11 \cdot 13 \cdot 79 \cdot 3030509 \cdot 62786617$ \\
$16$ & $2^{94} \cdot 3^{28} \cdot 5^6 \cdot 7^3 \cdot 11 \cdot 13 \cdot 17347153 \cdot 1697576489134893449$ \\
\bottomrule
\end{tabular}
\caption{Prime factorisations of the Alon--Tarsi constants for $2 \le n \le 16$ (values in Table~\ref{tab:all}). All
factors were checked to be prime; the largest has $19$ digits.}
\label{tab:fact}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize, x=0.62cm, y=0.042cm]
  \draw[thin, -{Stealth[length=1.6mm]}] (1,0) -- (17,0) node[right] {$n$};
  \draw[thin, -{Stealth[length=1.6mm]}] (1,0) -- (1,132);
  \foreach \y in {0,40,80,120} {\draw[thin] (0.85,\y) -- (1,\y) node[left=2pt] {$\y$};}
  \foreach \x in {2,4,...,16} {\draw[thin] (\x,0) -- (\x,-2) node[below] {$\x$};}
  \draw[thin, gray] (2,1) -- (4,6) -- (6,15) -- (8,28) -- (10,45) -- (12,66) -- (14,91) -- (16,120);
  \foreach \x/\y in {2/1, 4/6, 6/15, 8/28, 10/45, 12/66, 14/91, 16/120} {\draw[gray, fill=white] (\x,\y) circle (2.2pt);}
  \foreach \x/\y in {2/1, 4/6, 6/15, 8/28, 10/48, 12/66, 14/96, 16/120} {\fill (\x,\y) circle (1.4pt);}
  \node[left, font=\scriptsize] at (9.7,52) {$48 = \binom{10}{2} + 3$};
  \node[left, font=\scriptsize] at (13.7,101) {$96 = \binom{14}{2} + 5$};
  \draw[gray, fill=white] (1.8,124) circle (2.2pt);
  \node[right, font=\scriptsize] at (2.0,124) {$\binom n2$};
  \fill (1.8,113) circle (1.4pt);
  \node[right, font=\scriptsize] at (2.0,113) {exponent of $2$ in $L_n^e - L_n^o$};
\end{tikzpicture}
\caption{The exponent of $2$ in $L_n^e - L_n^o = n!\,(n-1)!\,\AT(n)$ compared with $\binom n2$, for even $n \le 16$.}
\label{fig:valuation}
\end{figure}

\FloatBarrier
\section{Concluding remarks}\label{sec:conclusion}

The block traces suggest an approach to the conjecture itself, but it fails. For even $n = 2d$ the sign in the first formula of
Theorem~\ref{thm:even} is $(-1)^{\binom n2 + d} = 1$, so if all block traces $T_\nu$ were nonnegative and one of them
positive, then $\AT(n) > 0$. They are not.

The block traces are integers (Lemma~\ref{lem:integral}), and by Lemma~\ref{lem:tracebound} each is at most
$H_\nu H_{\nu^c}$ in absolute value. For even $n \le 14$ this bound is below half the product of all primes computed for
that order, including the control prime (at $n = 12$ all seven primes are needed; $\log_2$ of the largest bound is
$269.3$ for $n = 14$, against $279.0$ bits of primes), so each block trace is determined by its residues. I reconstructed all of them; their weighted sums reproduce $\AT(n)$ exactly. As in Section~\ref{sec:comp}, the
following statistics refer to the partitions $\nu$ of $d^2$ with at most $d$ parts, $\nu_1 \le n$ and nonzero fixed
subspace; for all other $\nu$ in this range $T_\nu = 0$ by Lemma~\ref{lem:fixed}(3). For $n = 6, 8, 10$ all these
block traces are positive. For $n = 12$ exactly $2$ of the $494$ block traces are negative and $6$ vanish, and for
$n = 14$ exactly $65$ of the $2937$ are negative and $4$ vanish. The negative terms are among the smallest (Figure~\ref{fig:contributions}) and amount to $1.0 \cdot 10^{-5}$ and
$5.3 \cdot 10^{-6}$ of the sum. Positivity of the single terms thus fails only by a very small amount.

\begin{figure}[ht]
\centering
\input{figures/contributions}
\caption{The absolute values $|s_{\nu'}(1^n)\,T_\nu| \big/ \sum_\mu s_{\mu'}(1^n)\,T_\mu$ of the terms of the first
formula of Theorem~\ref{thm:even}, relative to their sum and sorted in decreasing order, on a logarithmic scale, for
$n = 12$ ($488$ nonzero terms) and $n = 14$ ($2933$ nonzero terms). The circles mark the negative terms.}
\label{fig:contributions}
\end{figure}

For the next orders the obstacle is the size of the fixed subspaces. For $n = 16$ the largest one has dimension $19595$,
and the dense linear algebra on the largest subspaces dominates the running time. I have no reliable estimate for
$n = 18$: extrapolations of the measured work from $n = 10, 12, 14$ differ by orders of magnitude, but all of them put
$n = 18$ far beyond the present computation.

The results of Section~\ref{sec:2} and the reconstruction of Section~\ref{sec:comp} from the computed residues are
formalised in Lean 4 with Mathlib (version 4.34.0) and checked by the Lean kernel, with the cited theorems of Stones
and Wanless and of Berndsen as hypotheses. The sources are in the repository of Section~\ref{sec:comp}.

The data raise some questions. Why does the exponent of $2$ in $L_n^e - L_n^o$ equal $\binom n2$, except at $n = 10$
and $n = 14$? Why are almost all block traces positive, and is there a decomposition of $T_\nu$ into a positive main part
and a small correction? In these data every $T_\nu$ is divisible by $(d!)^4$, and the greatest common divisor of the block traces is
$2^{r} (d!)^4$ with $r = 6, 12, 20, 36, 44$ for $n = 2d = 6, \dots, 14$. Where do the further powers of $2$ come
from?

\FloatBarrier
\appendix
\section{The block calculator}\label{sec:algo}

This appendix describes the reference kernel of the program, which computes the block traces of
Proposition~\ref{prop:odd} and Theorem~\ref{thm:even} modulo a prime $p$, and states the formulas it evaluates; the
program itself remains the complete specification. All quantities are rational. As described in
Section~\ref{sec:comp}, their denominators come from the Gelfand--Tsetlin formulas, which are products of small integers,
and from the inverses of coordinate and pairing matrices; the kernel stops if a number it divides by is $0$ modulo $p$
or a matrix it inverts is singular modulo $p$. The faster kernels used for $n = 15, 16$ compute the same traces and are described at the end.

\subsection{Gelfand--Tsetlin coordinates}

A \emph{colour} is a coordinate of $\Q^d$, and the \emph{content} of a weight vector of $S_\nu(\Q^d)$ is its weight
$c = (c_1, \dots, c_d)$. The module $S_\nu(\Q^d)$ has the Gelfand--Tsetlin basis $\xi_\Lambda$ indexed by patterns
$\Lambda = (\lambda^{(d)} = \nu, \lambda^{(d-1)}, \dots, \lambda^{(1)})$ of interlacing partitions; $\xi_\Lambda$ has
content $c_k = |\lambda^{(k)}| - |\lambda^{(k-1)}|$. With $l_{ki} = \lambda^{(k)}_i - i + 1$ the generators act by
\cite[Theorem~2.3]{Molev}
\[
  E_{k,k+1}\, \xi_\Lambda = -\sum_i \frac{\prod_j (l_{ki} - l_{k+1,j})}{\prod_{j \ne i} (l_{ki} - l_{kj})}\,
  \xi_{\Lambda + \delta_{ki}}, \qquad
  E_{k+1,k}\, \xi_\Lambda = \sum_i \frac{\prod_j (l_{ki} - l_{k-1,j})}{\prod_{j \ne i} (l_{ki} - l_{kj})}\,
  \xi_{\Lambda - \delta_{ki}},
\]
where $\Lambda \pm \delta_{ki}$ changes $\lambda^{(k)}_i$ by $\pm 1$ and terms with a pattern that does not interlace
are omitted. The basis is orthogonal for the contravariant form, the symmetric bilinear form with $\langle \xi, \xi
\rangle = 1$ for the highest vector $\xi$ and $\langle E_{ij} u, w\rangle = \langle u, E_{ji} w\rangle$, with explicit
norms that are products of factorials of differences $l_{ki} - l_{kj}$ and $l_{ki} - l_{k-1,j}$
\cite[Section~2]{Molev}. Restriction to
$\mathrm{GL}_{d-1}$ removes the top row of the pattern, so $S_\nu(\Q^d)$ is the orthogonal sum of the modules
$S_\mu(\Q^{d-1})$ over the partitions $\mu$ that interlace $\nu$; the vectors of content $c$ come from those $\mu$ with
$|\nu| - |\mu| = c_d$, that is, from the $\mu$ with $\nu/\mu$ a horizontal strip of $c_d$ boxes.

The transposition of the last two colours is needed to impose invariance. It is expressed through the generators.

\begin{lemma}\label{lem:swap}
Let $s$ be the transposition matrix in $\mathrm{GL}_2$, $E = E_{12}$, $F = E_{21}$, and let $v$ be a vector of weight
$(x, y)$ in a polynomial representation of $\mathrm{GL}_2$. Put $h = |x - y|$, $t = \min(x, y)$, and $(U, V) = (E, F)$
if $x \ge y$, otherwise $(U, V) = (F, E)$. Then
\[
  s\,v = (-1)^t\, V^h \sum_{k=0}^{t} \frac{(-1)^k}{k!\,(k+h)!} \prod_{j=0}^{k-1} \bigl(VU - j(h+j+1)\bigr)\, v .
\]
\end{lemma}

\begin{proof}
It suffices to check the formula on each irreducible summand $\det^\ell \otimes \mathrm{Sym}^{x+y-2\ell}$, where $v$ is
a multiple of one monomial. There $VU$ acts on $v$ by $r(r+h+1)$ with $r = t - \ell$, the factors of the product are
$(r-j)(r+h+1+j)$, and the sum is a terminating Vandermonde sum with value $(-1)^r r!/(r+h)!$. The operator $V^h$
multiplies the monomial by $(r+h)!/r!$ and moves it to the weight $(y, x)$, so the right-hand side is $(-1)^{t+r} =
(-1)^\ell$ times the swapped monomial. This is the action of $s$, since $\det(s)^\ell = (-1)^\ell$ and $s$ swaps the
two variables of $\mathrm{Sym}$.
\end{proof}

\subsection{Fixed subspaces}

Write a content $c$ as a sequence of maximal blocks of consecutive equal entries, of lengths $m_1, \dots, m_k$ and
values $t_1, \dots, t_k$. Let $W_{\nu,c} \subseteq S_\nu(\Q^d)$ be the space of vectors of content $c$ that are fixed by
the permutations of colours inside each block. Restricting to $\mathrm{GL}_{m_1} \times \dots \times \mathrm{GL}_{m_k}$
and applying Remark~\ref{rem:plethysm} to each factor gives
\[
  \dim W_{\nu,c} = \Bigl\langle s_\nu,\ \prod_{i=1}^{k} h_{m_i}[h_{t_i}] \Bigr\rangle .
\]
The spaces $V_a$ and $V_b$ of Lemma~\ref{lem:fixed} are $W_{\nu,(b^a)}$ and $W_{\nu,(a^b)}$, with a single block. The
recursion below also needs the spaces with non-constant content that occur on the way (prefixes of contents, and
the contents of the hole blocks). Only colours inside one block are symmetrised, not colours of equal content in
different blocks; Algorithm~\ref{alg:basis} relies on this. The dimensions are computed in advance by exact symmetric function arithmetic; this
gives the \emph{plan} of a run, the list of all pairs $(\nu, c)$ that occur with their dimensions $q$ and their
children.

Each $W_{\nu,c}$ is stored by a matrix $X_{\nu,c}$ whose columns are an orthogonal basis, written in the
\emph{ambient} space
\[
  A_{\nu,c} = \bigoplus_{\mu} W_{\mu,c'} , \qquad c' = (c_1, \dots, c_{d-1}),
\]
the sum over the children $\mu$ of $\nu$ (horizontal strips of $c_d$ boxes). The ambient space carries the diagonal
form whose entries are the norms of the children's basis vectors times the Gelfand--Tsetlin norm factor of the step
from $\nu$ to $\mu$. Algorithm~\ref{alg:basis} builds these bases from the smallest $d$ upwards. It is called only for
admissible pairs, in which $\nu$ has at most $d$ parts and $c$ is a weight of $S_\nu(\Q^d)$; for any other pair
$W_{\nu,c} = 0$, and such children are left out of the ambient sums. For $d = 1$ the only admissible pair is
$\nu = (c_1)$, and $W_{\nu,c} = S_\nu(\Q^1)$ is one-dimensional.

\begin{algorithm}[ht]
\caption{Basis of the fixed subspace $W_{\nu,c}$}\label{alg:basis}
\begin{algorithmic}[1]
\If{$d = 1$} \Return the basis $(1)$ \EndIf
\State form the ambient space $A_{\nu,c} = \bigoplus_\mu W_{\mu,c'}$ with its diagonal form
\State $g \gets$ the length of the last block of $c$
\If{$g = 1$} \Return the identity basis of $A_{\nu,c}$ \EndIf
\State $\sigma \gets$ the matrix of the transposition of the colours $d-1$ and $d$ on $A_{\nu,c}$, followed by the
  orthogonal projection onto $A_{\nu,c}$; its entries are computed through the grandchildren with Lemma~\ref{lem:swap}
\State $P \gets \frac1g\,(I + (g-1)\,\sigma)$
\State check $\Tr P = q$; choose $q$ columns of $P$ by pivoting on its diagonal and orthogonalise them
\State \Return these columns as $X_{\nu,c}$, with their norms
\end{algorithmic}
\end{algorithm}

The ambient space consists of vectors fixed by the permutations inside the blocks of $c'$, and the blocks of $c$
are those of $c'$ except that the last one grows by the colour $d$. On such vectors the average over the
permutations of the last block of $c$ is $\frac1g\bigl(1 + (g-1)\,\pi\sigma\bigr)$, where $\pi$
is the average over the permutations of the first $g-1$ of them; $\pi$ is the orthogonal projection onto the ambient
space. So $P$ is the orthogonal projection onto $W_{\nu,c}$, its trace is $\dim W_{\nu,c}$, and its columns span
$W_{\nu,c}$. The program checks $\Tr P = q$ against the plan in every field.

\subsection{Coefficient maps}

The map $\Theta_\nu = [X^{J}]\,S_\nu(X)$ and its relatives take the coefficient of a product of variables, one row of
the matrix at a time. Let $x_k^{\mathsf T}$ be row $k$ of $X$, let $Z$ be the $(d+1) \times d$ matrix with rows
$I_d$ and $x_k^{\mathsf T}$, and let $\tilde Y$ be the $d \times (d+1)$ matrix obtained from $X$ by replacing row $k$
by zero and appending the column $e_k$. Then $X = \tilde Y Z$, so $S_\nu(X) = S_\nu(\tilde Y)\, S_\nu(Z)$, and $Z$ is
$\exp(\sum_i x_{ki} E_{d+1,i})$ applied after the natural embedding of $\Q^d$ into $\Q^{d+1}$. The operators
$E_{d+1,i}$ commute, so the coefficient of $\prod_i x_{ki}^{\delta_i}$ in $S_\nu(Z)$ is $\prod_i E_{d+1,i}^{\delta_i}$
applied after the embedding of $S_\nu(\Q^d)$ into $S_\nu(\Q^{d+1})$. This operator moves one unit of content from each
colour $i$ with $\delta_i = 1$ to the new colour $d+1$, which $\tilde Y$ then sends to row $k$. Here $\delta = (1, \dots,
1)$ for a full row and $\delta$ has one entry $0$ for a row of $J - I$. The \emph{local row} $L^{c,\delta}_{\nu,\lambda}$ is the matrix of this operator
from $W_{\nu,c}$ to $W_{\lambda,c-\delta}$, followed by the orthogonal projection.

Moving the new colour from the first position to the last by transpositions of neighbouring colours, each preceded by
the corresponding $E_{i,i+1}^{\delta_i}$, changes only one row of a Gelfand--Tsetlin pattern at each step. The last step
involves three rows and Lemma~\ref{lem:swap}. This gives the recursion, from the bases of the children $\eta$ of $\nu$
and $\zeta$ of $\lambda$,
\[
  L_{\nu,\lambda} = G_\lambda^{-1} \sum_{\eta, \zeta} r(\nu,\eta)\, \gamma(\nu,\eta,\zeta;\lambda,\delta_d)\,
  \mathcal N(\lambda,\zeta)\, X_{\lambda,\zeta}^{\mathsf T}\, G_\zeta\, L_{\eta,\zeta}\, X_{\nu,\eta},
\]
where $\delta_d$ is the last entry of $\delta$, $X_{\nu,\eta}$ is the block of $X_{\nu,c}$ belonging to the child
$\eta$, $L_{\eta,\zeta}$ is the local row one level lower (for $\delta$ without its last entry), $G_\zeta$ is the
diagonal matrix of the norms of the basis of $W_{\zeta,\cdot}$, $\mathcal N(\lambda,\zeta)\,G_\zeta$ is the form of the ambient
space of $W_{\lambda,c-\delta}$ on the block of $\zeta$, and $G_\lambda$ is the diagonal matrix of the norms of the
columns of $X_{\lambda,c-\delta}$. The three scalars are as follows.

The coefficient $\gamma$: in $S_\nu(\Q^{d+1})$ take the pattern with rows $\nu, \eta, \zeta$ in the levels $d+1, d, d-1$.
The colours $d$ and $d+1$ have the weights $x = |\eta| - |\zeta|$ and $y = |\nu| - |\eta|$. Apply
$E_{d,d+1}^{\delta_d}$, which moves the weights to $(x+\delta_d,\, y-\delta_d)$, and then the transposition of the
colours $d$ and $d+1$ in the form of Lemma~\ref{lem:swap} for these weights. Each generator in these formulas changes
only the middle row, by the formulas of \cite[Theorem~2.3]{Molev}, so the result is a combination
$\sum_\lambda \gamma(\nu,\eta,\zeta;\lambda,\delta_d)$ of the patterns with rows $\nu, \lambda, \zeta$; this defines $\gamma$.

The norm factor: with $l_i = \nu_i - i + 1$ and $m_j = \mu_j - j + 1$,
\[
  \mathcal N(\nu,\mu) = \prod_{1 \le i \le j \le d-1} \frac{(l_i - m_j)!}{(m_i - m_j)!}
    \prod_{1 \le i < j \le d} \frac{(l_i - l_j - 1)!}{(m_i - l_j - 1)!} .
\]

The embedding ratio is $r(\nu,\eta) = \theta(\nu,d)\,\psi(\eta,d-1) / \theta(\eta,d-1)$ with
\[
  \theta(\nu,d) = \Bigl(\prod_{j=1}^{d} \nu_j!\, \prod_{i=1}^{d-1}\prod_{j=1}^{i} (\nu_j + i - j + 1)\Bigr)^{-1}, \qquad
  \psi(\mu,i) = \prod_{j=1}^{i} (\mu_j + i - j + 1).
\]
The base case $d = 1$ is the matrix $(1)$. Only the pairs $(\eta, \zeta)$ needed for the requested targets are visited.

To assemble a whole coefficient map, the program does not expand basis vectors. For each fixed subspace it selects $q$
Gelfand--Tsetlin patterns at which the basis has an invertible coordinate matrix $E$; these are found recursively by
pivoting, since the coordinate matrices of the children are invertible and $X_{\nu,c}$ has full column rank. A
coefficient map $\Theta$ from $W_{\nu,(a^b)}$ to $W_{\nu,(b^a)}$ is then determined by its values $G = E\,\Theta$ at the
selected patterns $\Lambda = (\lambda^{(1)}, \dots, \lambda^{(a)} = \nu)$ of the target. Row $k = 0, \dots, a-1$ of the
matrix of variables contributes the block of the local row from $W_{\lambda^{(a-k)},((a-k)^b)}$ to
$W_{\lambda^{(a-k-1)},((a-k-1)^b)}$, with $\lambda^{(0)} = \varnothing$ and $\delta = (1, \dots, 1)$ (one entry $0$ and the
contents adjusted for a hole block). The product of these blocks, from $k = a-1$ down to $k = 0$, is a row vector on
$W_{\nu,(a^b)}$, and the row of $G$ at $\Lambda$ is this vector times
\[
  \operatorname{sc}(\Lambda) = \prod_{k=0}^{a-1} I(\Delta_k, b) \Big/ \prod_{i=0}^{b-1} I(\varnothing^i \Lambda, 0).
\]
Here $\Delta_k = (\mu^{\le 1}, \dots, \mu^{\le b}, \lambda^{(a-k+1)}, \dots, \lambda^{(a)})$ with $\mu = \lambda^{(a-k)}$
and $\mu^{\le i}$ its first $i$ parts, $\varnothing^i \Lambda$ is $\Lambda$ preceded by $i$ empty partitions, and for a
sequence $\Pi = (\pi^{(1)}, \dots, \pi^{(R)})$ with top $\pi = \pi^{(R)}$ and $0 \le s \le R$
\[
  I(\Pi, s) = \prod_{t=1}^{s} \frac{(\pi^{(s)}_t + s - t + 1)!}{(\pi_t + s - t + 1)!}\;
  \prod_{i=s+2}^{R} \prod_{t=1}^{i-1} \frac{\pi^{(i-1)}_t + i - t}{\pi_t + i - t}\; \Big/ \prod_{t=s+1}^{R} \pi_t! .
\]
These factors convert the products of local rows, which are normalised by the embeddings $\theta$ and $\psi$, into coordinates
of the Gelfand--Tsetlin basis. Finally $\Theta = E^{-1} G$ (Algorithm~\ref{alg:trace}).

\subsection{Pairing and traces}

The diagonal maps come from Lemma~\ref{lem:inverse} through the pairing between $W_{\nu,c}$ and $W_{\kappa,c^*}$ for
the complementary partition $\kappa$. Its matrix is computed recursively along the same branching,
\[
  F_{\nu,\kappa} = \sum_{\mu} \frac{(-1)^{|\mu|}}{\prod_{i<j}(\mu_i - i - \mu_j + j)}\; X_{\nu,\mu}^{\mathsf T}\,
  F_{\mu,\mu^c}\, X_{\kappa,\mu^c},
\]
the sum over the children $\mu$ of $\nu$, with $\mu^c$ the complementary child of $\kappa$ and $F = (1)$ for $d = 1$. If the pairing of
$u \in W_{\nu,c}$ and $w \in W_{\kappa,c^*}$ is $u^{\mathsf T} F w$, the adjoint of a map $Y$ on $W_{\kappa,c^*}$ is
$(F^{\mathsf T})^{-1} Y^{\mathsf T} F^{\mathsf T}$; a common scalar factor of $F$ is irrelevant.

\begin{algorithm}[ht]
\caption{One field: the block traces and $\AT(n)$ modulo $p$}\label{alg:trace}
\begin{algorithmic}[1]
\State build all bases of the plan (Algorithm~\ref{alg:basis}) and all requested local rows, by increasing $d$
\For{each partition $\nu$ of the plan}
  \State $\Theta \gets$ coefficient map of $\nu$: products of local rows along the selected patterns, then solve with $E$
  \If{$n$ even}
    \State $\Theta^c \gets$ the same for the complement $\nu^c$; \ $F \gets F_{\nu,\nu^c}$
    \State check that $\Theta$ is self-adjoint for the diagonal form
    \State $M \gets (F^{\mathsf T})^{-1}\,(\Theta^c)^{\mathsf T}\, F^{\mathsf T}\; \Theta$; \quad $T_\nu \gets \Tr(M^2)$
      \Comment{also $T_{\nu^c}$}
  \Else
    \State $C \gets$ coefficient map of the rectangular block, $B \gets$ its adjoint for the diagonal forms
    \State $A, D \gets (F^{\mathsf T})^{-1} Y^{\mathsf T} F^{\mathsf T}$ for the coefficient maps $Y$ of the hole blocks
      of the complements
    \State $T_\nu \gets \Tr(A B D C)$
  \EndIf
\EndFor
\State $S \gets \sum_\nu s_{\nu'}(1^m)\, T_\nu$; \quad \Return $\AT(n) \bmod p$ from $S$ by Proposition~\ref{prop:odd}
  or Theorem~\ref{thm:even}
\end{algorithmic}
\end{algorithm}

Algorithm~\ref{alg:trace} is run once for each prime of the schedule. The driver then checks each field: every partition
of the plan has a trace, for even $n$ complementary partitions have equal traces, the weights agree with the hook-content formula,
and the normalised sum agrees with the kernel's own residue. Finally it reconstructs $\AT(n)$ by the Chinese remainder
theorem as in Section~\ref{sec:comp}, and compares the result with the control prime, when there is one.

\subsection{The faster kernels}

The kernels used for $n = 15, 16$ compute the same traces with the same formulas, with three changes. First, their plan
is a folded tower in which every fixed subspace has constant content and every local row removes one box from each
colour, so that whole coefficient maps are composed from a few shared rectangular pieces. Second, for even $n$ they use
the second formula of Theorem~\ref{thm:even} and compute one trace for each complementary pair; when one member of a pair has $n$ columns, its
weight in the second formula is $0$, but its coefficient map is still needed for the trace. Third, the work is cut into independent jobs (batches of partitions for $n = 15$, packets of
complementary pairs for $n = 16$), each a separate process with its own record, so that a run can be split and resumed.
Their dense products use primes below $2^{16}$, so a dot product of length up to $2097280$ is exact in double
precision (Section~\ref{sec:comp}).

\Needspace{8\baselineskip}
\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript. The author critically
reviewed the mathematical arguments and references, cross-checked the computer-assisted results as described in
Sections~\ref{sec:comp} and~\ref{sec:checks}, and takes full responsibility for the content.

{\small\raggedright

}
\end{document}